\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,microtype}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{qline}{RGB}{50,65,87}
\definecolor{qfocus}{RGB}{0,103,104}
\definecolor{qpaper}{RGB}{244,247,250}
\tikzset{
 qvertex/.style={circle,draw=ink,fill=qpaper,text=ink,font=\small\bfseries,
        inner sep=0pt,minimum size=6.0mm,line width=.8pt,outer sep=.45pt},
 qedge/.style={draw=qline,text=qline,line width=.73pt,-{Stealth[length=2.05mm,width=1.42mm]},shorten >=.45pt},
 qstrong/.style={qedge,draw=qfocus,text=qfocus,line width=1.38pt,
       -{Stealth[length=2.38mm,width=1.68mm]}},
 qmark/.style={font=\small,fill=white,inner sep=.85pt},
 qover/.style={preaction={draw=white,line width=3.8pt,-,shorten <=3pt,shorten >=3pt}}
}
\newcommand{\qv}[3]{\node[qvertex] (v#1) at (#2,#3) {#1};}
\newcommand{\qa}[6]{\draw[#1] (v#2) to[bend left=#4] node[qmark,#5] {$#6$} (v#3);}
\definecolor{ink}{RGB}{15,49,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Serre relations for quiver Yangians associated with local toric del Pezzo surfaces},pdfauthor={Yexu Xing},pdfsubject={Critical Hall algebras, canonical crystals and Shapovalov forms}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{cor}[lem]{Corollary}
\newtheorem{prop}[lem]{Proposition}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\Rem}{\operatorname{Rem}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\pol}{\operatorname{Pol}}
\newcommand{\Yp}{\widetilde Y^+}
\newcommand{\HC}{\operatorname{HC}}
\newcommand{\Rad}{\operatorname{rad}}
\newcommand{\chg}{\operatorname{chg}}
\newcommand{\JJ}{J_{\rm face}}
\newcommand{\JS}{J_{\rm sh}}
\newcommand{\tr}{\operatorname{Tr}}
\title{Serre relations for quiver Yangians\\associated with local toric del Pezzo surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the Serre relations for the positive halves of the quiver Yangians attached to five local toric del Pezzo surfaces. We fix one quiver per surface and work over the equivariant fraction field with a potential-preserving arrow torus and two rationally independent weight periods. For every origin the kernel on the canonical crystal equals the radical of the universal Shapovalov form. Modulo the quadratic exchanges, one sequence of coefficients per face generates this ideal minimally. The localised critical cohomological Hall algebra is spherical and its sign twist is the common quotient. We describe the vacuum module and give a filtered basis and a character formula for the algebra.

For any finite loopless quiver, universal reduction gives the sign twist of the vertex-generated shuffle algebra when each Cartan current acts by a Laurent series at infinity on every vector. For del Pezzo quivers from basic directed tilting bundles $E$ on $S$ with $\operatorname{Ext}^{>0}_S(E,E\otimes K_S^{-1})=0$, we allow any diagonal torus action preserving the potential. In each field fibre the positive half identifies with the signed spherical Hall algebra. It exhausts the signed Hall algebra exactly when multiplication by the canonical class on the equivariant cohomology of $S$ is invertible in that fibre. For $K_S^2\le5$ the Hall class of the family of point modules always lies outside the image.
\end{abstract}
\section{Introduction}\label{sec:main}

Li and Yamazaki proposed two criteria for the higher relations among the raising currents of a quiver Yangian~\cite[\S4.4, (4.33)--(4.34)]{LY}. One tests annihilation of every state of a crystal. The other takes the radical of a contravariant form and depends on the highest weight.

For the five quivers in Table~\ref{tab:faces}, the kernel on the crystal equals the radical at a universal highest weight for every choice of origin. At the crystal weight itself the radical is larger, but its largest two-sided subideal recovers the same relations.

The Hall image is given by vanishing on faces~\cite[Theorem~1.6]{X}. We transport the multiplicative presentation of Negu\c{t}~\cite[Theorem~1.13]{N} to rational currents, settling the sufficiency question of~\cite[Remark~1.15]{N} for these quivers and our projection convention. Restriction to a face line separates its relations even from those of faces on the same vertices.

Two independent periods separate lifts of each vertex. This lets us test faithfulness on paths that can be added in any order. The Shapovalov calculation removes one variable at a time and works for every finite loopless quiver. It gives the comparison proposed in~\cite[\S3.7, n.~38]{L} whenever the vertex-generated algebra has this shuffle realisation.

For the del Pezzo presentations of~\cite[\S1.1]{X}, Theorem~\ref{thm:surface} identifies the universal quotient in each field fibre with the spherical part of the signed Hall algebra. On a non-toric surface, Corollary~\ref{cor:nontoric} detects the failure of surjectivity in the dimension vector of the point modules.

For the five toric quivers, saturation recovers the integral Hall image even though the face presentation can acquire torsion. We construct a basis of normal words and lift the Poincar\'e--Birkhoff--Witt basis of Davison and Meinhardt~\cite[Corollary~6.13]{DM} using the filtration by Chern-root degree. The face equations determine the character.

\clearpage
\subsection{Quivers, weights and conventions}\label{sec:weights}
We work over the complex numbers in geometry and use rational cohomology. We write $\mathbb N=\{0,1,\ldots\}$. The indicator $[P]$ of a condition $P$ is one if $P$ holds and zero otherwise. Empty products and zeroth powers, including $0^0$, are one. All algebras are associative and unital. Operators act from right to left.

For a smooth toric del Pezzo surface $S$, the local geometry is the threefold $\operatorname{Tot}(K_S)$, the total space of its canonical bundle. We fix one quiver with potential for each $S$ as in~\cite[Figure~3 and \S7.1]{X}. In Table~\ref{tab:faces}, $\mathbb F_0=\mathbb P^1\times\mathbb P^1$ uses the square quiver (phase~I). The surfaces $\mathbb F_1,\mathrm{dP}_2,\mathrm{dP}_3$ are the blow-ups of $\mathbb P^2$ at one, two and three points in general position.

Fix a row of Table~\ref{tab:faces}. Its quiver $Q$ has ordered vertex set $I=\{1,\ldots,n\}$ and arrow set $Q_1$. Each entry $ij$ specifies an arrow $i\to j$. Name the arrows $a,b,c,\ldots$ in the given order, including parallel arrows separately. The two lists of cyclic words give the sets $\mathcal F_+$ and $\mathcal F_-$ of positive and negative faces. Put $\mathcal F=\mathcal F_+\cup\mathcal F_-$. We record paths in traversal order. A word $\alpha_1\cdots\alpha_k$ represents the product $\alpha_k\cdots\alpha_1$ in the path algebra $\mathbb C Q$. For a face $F$ write $[F]_{\rm cyc}$ for the resulting cycle modulo commutators. The potential is
\[
 W=\sum_{F\in\mathcal F_+}[F]_{\rm cyc}
     -\sum_{F\in\mathcal F_-}[F]_{\rm cyc}.
\]
For example, $bei$ in Figure~\ref{fig:atlas} contributes $ieb$ on $\mathbb F_1$. Every face has distinct vertices. Each arrow occurs once with each sign. There are no loops or oppositely directed pairs.

A complex algebraic torus $T$ acts on each arrow $\alpha$ by a character $\chi_\alpha$. Write $BT$ for its classifying stack. Our coefficient ring, coefficient field and additive weights are
\[
 A=H^*(BT,\mathbb Q),\qquad K=\operatorname{Frac}(A),\qquad
 w_\alpha=c_1(\chi_\alpha)\in H^2(BT,\mathbb Q).
\]
Use the traversal order to orient positive polygons and the opposite order for negative polygons. Glue equally labelled edges respecting the arrows. The resulting cell decomposition is a torus $\Sigma$ by~\cite[\S7.1]{X}. It is distinct from the acting group $T$. We require $\sum_{\alpha\in F}w_\alpha=0$ for each face $F$, so $W$ is invariant and the weights are a cellular cocycle on $\Sigma$. For an integral cycle $\gamma=\sum_{\alpha\in Q_1}m_\alpha\alpha$ its period is $w(\gamma)=\sum_\alpha m_\alpha w_\alpha$. Our period assumption is
\[
 w:H_1(\Sigma,\mathbb Z)\longrightarrow (K,+)
 \quad\text{is injective}.
\]
Equivalently the two periods on any integral basis are linearly independent over $\mathbb Q$. These are the standing assumptions for Table~\ref{tab:faces} unless stated otherwise.

\begin{table}[!htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l l l@{}}
\toprule
Surface & Endpoints in arrow order & Positive faces & Negative faces\\
\midrule
$\mathbb P^2$ & $12\ 12\ 12\ 23\ 23\ 23\ 31\ 31\ 31$ & $bfg,\ cdh,\ aei$ & $ceg,\ afh,\ bdi$\\
$\mathbb F_0$ & $12\ 12\ 23\ 23\ 34\ 34\ 41\ 41$ & $acfh,\ bdeg$ & $adfg,\ bceh$\\
$\mathbb F_1$ & $12\ 13\ 23\ 23\ 34\ 34\ 34\ 41\ 41\ 42$ & $adfh,\ bei,\ cgj$ & $acfi,\ bgh,\ dej$\\
$\mathrm{dP}_2$ & $12\ 12\ 23\ 23\ 34\ 35\ 41\ 45\ 51\ 52\ 24$ & $bcfi,\ adeg,\ khj$ & $bkg,\ dfj,\ acehi$\\
$\mathrm{dP}_3$ & $12\ 23\ 34\ 45\ 56\ 61\ 13\ 24\ 35\ 46\ 51\ 62$ & $abcdef,\ gik,\ hjl$ & $biel,\ gcjf,\ ahdk$\\
\bottomrule
\end{tabular}
\caption{The five quivers. Read $ij$ as $i\to j$ and name the successive arrows $a,b,c,\ldots$ in each row. Face words give traversal order.}\label{tab:faces}
\end{table}
\clearpage
\begin{figure}[p]
\centering
\begin{tikzpicture}
\begin{scope}[shift={(-3.97,0)}]
 \qv{1}{0}{1.68}\qv{2}{2.17}{-1.32}\qv{3}{-2.17}{-1.32}
 \qa{qedge}{1}{2}{24}{pos=.50}{a}
 \qa{qstrong}{1}{2}{0}{pos=.50}{b}
 \qa{qedge}{1}{2}{-24}{pos=.50}{c}
 \qa{qedge}{2}{3}{22}{pos=.50}{d}
 \qa{qedge}{2}{3}{0}{pos=.50}{e}
 \qa{qstrong}{2}{3}{-22}{pos=.50}{f}
 \qa{qstrong}{3}{1}{24}{pos=.50}{g}
 \qa{qedge}{3}{1}{0}{pos=.50}{h}
 \qa{qedge}{3}{1}{-24}{pos=.50}{i}
 \node at (0,-2.57) {$\mathbb P^2\quad\textcolor{qfocus}{bfg}$};
\end{scope}
\begin{scope}[shift={(3.97,0)}]
 \qv{1}{-2.03}{1.35}\qv{2}{2.03}{1.35}\qv{3}{2.03}{-1.35}\qv{4}{-2.03}{-1.35}
 \qa{qstrong}{1}{2}{14}{midway}{a}
 \qa{qedge}{1}{2}{-14}{midway}{b}
 \qa{qstrong}{2}{3}{20}{midway}{c}
 \qa{qedge}{2}{3}{-20}{midway}{d}
 \qa{qedge}{3}{4}{-14}{midway}{e}
 \qa{qstrong}{3}{4}{14}{midway}{f}
 \qa{qedge}{4}{1}{-20}{midway}{g}
 \qa{qstrong}{4}{1}{20}{midway}{h}
 \node at (0,-2.57) {$\mathbb F_0\quad\textcolor{qfocus}{acfh}$};
\end{scope}
\begin{scope}[shift={(-3.97,-5.60)}]
 \qv{1}{-2.04}{1.49}\qv{2}{2.04}{1.49}\qv{3}{2.04}{-1.19}\qv{4}{-2.04}{-1.19}
 \qa{qedge}{1}{2}{0}{midway}{a}
 \qa{qedge}{2}{3}{20}{midway}{c}
 \qa{qedge}{2}{3}{-20}{midway}{d}
 \qa{qstrong}{3}{4}{20}{midway}{e}
 \qa{qedge}{3}{4}{0}{midway}{f}
 \qa{qedge}{3}{4}{-20}{midway}{g}
 \qa{qedge}{4}{1}{-20}{midway}{h}
 \qa{qstrong}{4}{1}{20}{midway}{i}
 \qa{qedge}{4}{2}{0}{pos=.28}{j}
 \qa{qstrong,qover}{1}{3}{0}{pos=.30}{b}
 \node at (0,-2.48) {$\mathbb F_1\quad\textcolor{qfocus}{bei}$};
\end{scope}
\begin{scope}[shift={(3.97,-5.60)}]
 \qv{1}{0}{1.98}\qv{2}{2.53}{.54}\qv{3}{1.57}{-1.70}
 \qv{4}{-1.57}{-1.70}\qv{5}{-2.53}{.54}
 \qa{qstrong}{1}{2}{17}{midway}{a}
 \qa{qedge}{1}{2}{-15}{midway}{b}
 \qa{qstrong}{2}{3}{20}{midway}{c}
 \qa{qedge}{2}{3}{-17}{midway}{d}
 \qa{qstrong}{3}{4}{0}{midway}{e}
 \qa{qstrong}{4}{5}{0}{midway}{h}
 \qa{qstrong}{5}{1}{0}{midway}{i}
 \qa{qedge}{5}{2}{0}{pos=.54}{j}
 \qa{qedge}{3}{5}{0}{pos=.205}{f}
 \qa{qedge,qover}{4}{1}{0}{pos=.22}{g}
 \qa{qedge,qover}{2}{4}{0}{pos=.26}{k}
 \node at (0,-2.48) {$\mathrm{dP}_2\quad\textcolor{qfocus}{acehi}$};
\end{scope}
\begin{scope}[shift={(-3.97,-11.07)}]
 \qv{1}{-1.43}{1.78}\qv{2}{1.43}{1.78}\qv{3}{2.86}{0}
 \qv{4}{1.43}{-1.78}\qv{5}{-1.43}{-1.78}\qv{6}{-2.86}{0}
 \qa{qstrong}{1}{2}{0}{midway}{a}
 \qa{qstrong}{2}{3}{0}{midway}{b}
 \qa{qstrong}{3}{4}{0}{midway}{c}
 \qa{qstrong}{4}{5}{0}{midway}{d}
 \qa{qstrong}{5}{6}{0}{midway}{e}
 \qa{qstrong}{6}{1}{0}{midway}{f}
 \qa{qedge}{1}{3}{0}{midway}{g}
 \qa{qedge}{3}{5}{0}{midway}{i}
 \qa{qedge}{5}{1}{0}{midway}{k}
 \qa{qedge,qover}{2}{4}{0}{midway}{h}
 \qa{qedge,qover}{4}{6}{0}{midway}{j}
 \qa{qedge,qover}{6}{2}{0}{midway}{l}
 \node at (0,-2.58) {$\mathrm{dP}_3\quad\textcolor{qfocus}{abcdef}$};
\end{scope}
\begin{scope}[shift={(3.97,-11.07)}]
 \node[anchor=west,font=\small\bfseries,text=ink] at (-2.86,1.55) {Reading a face};
 \draw[qstrong] (-2.82,.90)--(-1.60,.90);
 \node[anchor=west,font=\small] at (-1.40,.90) {Chosen arrow};
 \draw[qedge] (-2.82,.26)--(-1.60,.26);
 \node[anchor=west,font=\small] at (-1.40,.26) {Other arrow};
 \node[anchor=north west,text width=5.7cm,align=left,font=\small] at (-2.87,-.28)
 {On $\mathbb F_1$ the face $bei$ visits $1,3,4$.
 The arrows $f,g,h$ have both ends on that face.
 They contribute to the coefficients in~\eqref{eq:face}.};
\end{scope}
\end{tikzpicture}
\caption{The quivers of Table~\ref{tab:faces}. Thick arrows trace the face named below each diagram. Only numbered circles denote vertices. The drawings show incidence, whereas the signed cycles in Table~\ref{tab:faces} specify the torus tiling.}\label{fig:atlas}
\end{figure}
\clearpage
\subsection{The Hall algebra and the shuffle target}

For a dimension vector $\mathbf d=(d_i)_{i\in I}\in\mathbb N^I$ let $|\mathbf d|=\sum_i d_i$ and write $\mathbf e_i$ for the unit vector at $i$. Define
\[
 G_{\mathbf d}=\prod_{i\in I}{\rm GL}_{d_i}(\mathbb C),\qquad
 \mathcal R_{\mathbf d}=\bigoplus_{\alpha:i\to j}{\rm Hom}(\mathbb C^{d_i},\mathbb C^{d_j}),
 \qquad \mathcal M_{\mathbf d}=[\mathcal R_{\mathbf d}/(G_{\mathbf d}\times T)].
\]
Here $(g,t)$ sends $y_\alpha$ to $\chi_\alpha(t)g_j y_\alpha g_i^{-1}$. On all representations take $f_{\mathbf d}(y)=\tr W(y)$. For a function $f$ with zero fibre inclusion $\iota$, use shifted vanishing cycles $\phi_f$ given by the triangle $\phi_f\to\iota_*\mathbb Q\to\iota_*\psi_f\mathbb Q\to\phi_f[1]$, where $\psi_f$ denotes nearby cycles. Thus $\phi_0=\mathbb Q$. Our critical cohomological Hall algebra is
\[
 \mathcal H_T=\bigoplus_{\mathbf d\in\mathbb N^I}\ \bigoplus_{k\in\mathbb Z}
 H_c^k(\mathcal M_{\mathbf d},\phi_{f_{\mathbf d}})^\vee ,
\]
where the dual is degreewise. We keep the dimension grading and omit virtual shifts and Tate twists. For $\mathbf d=\mathbf a+\mathbf b$ let $\mathcal E_{\mathbf a,\mathbf b}$ classify a subrepresentation $U\subset V$ with dimensions $\dim U=\mathbf a$, $\dim(V/U)=\mathbf b$, modulo changes of basis and one common copy of $T$. In the correspondence
\[
 \mathcal M_{\mathbf a}\times_{BT}\mathcal M_{\mathbf b}
 \xleftarrow{\ p\ }\mathcal E_{\mathbf a,\mathbf b}
 \xrightarrow{\ \pi\ }\mathcal M_{\mathbf d},
 \qquad p(U\subset V)=(U,V/U),\quad\pi(U\subset V)=V,
\]
we use $\pi_*p^*(u\boxtimes_{BT}v)$, with the Thom--Sebastiani identification and the subobject first, as in~\cite[(1.4)--(1.7)]{X}.

Let $x_{i,a}$, $1\le a\le d_i$, be the Chern roots of the standard representation at vertex $i$. Call $i$ their colour. Put
\[
 P_{\mathbf d}=K[x_{i,a}:i\in I,\ 1\le a\le d_i],\qquad
 R_{\mathbf d}=P_{\mathbf d}^{\prod_i\mathfrak S_{d_i}},\qquad
 A_{ij}(s)=\prod_{\alpha:i\to j}(s+w_\alpha).
\]
In the list $U$ of labelled roots let $i_x$ denote the colour of $x$. For $p\in R_{\mathbf a}$ and $q\in R_{\mathbf b}$ sum once over splits $U=X\sqcup Y$ of the prescribed colour multiplicities. The shuffle product on $\bigoplus_{\mathbf d}R_{\mathbf d}$ is
\begin{equation}\label{eq:shuffle}
 (p\star q)(U)=\sum_{U=X\sqcup Y}p(X)q(Y)
 \prod_{x\in X,\,y\in Y}\zeta_{i_x i_y}(x,y),\qquad
 \zeta_{ij}(x,y)=\frac{A_{ij}(y-x)}{(y-x)^{[i=j]}}.
\end{equation}
Multiplying by the same-colour Vandermonde products makes the numerator alternating in each colour, so all apparent poles cancel. Associativity follows by expanding either triple product over the same ordered partitions. Write $\mathcal S$ for the unital subalgebra generated by the spaces $R_{\mathbf e_i}=K[x_{i,1}]$. Let $\mathcal W=\bigoplus_{\mathbf d}\mathcal W_{\mathbf d}$, where $\mathcal W_{\mathbf d}\subseteq R_{\mathbf d}$ consists of polynomials vanishing whenever a root $x_i$ is selected at each vertex of a face and $x_j-x_i+w_\alpha=0$ along every arrow $\alpha:i\to j$ of that face.

For either algebra the superscript $\epsilon$ means that we multiply the original product of elements of dimensions $\mathbf a,\mathbf b$, in this order, by
\begin{equation}\label{eq:twist}
 \epsilon(\mathbf a,\mathbf b)=(-1)^{\sum_{i>j}a_i b_j}.
\end{equation}
Bilinearity of the exponent gives associativity. In particular the product of one-root elements in colours $i,j$ acquires the sign $(-1)^{[i>j]}$.

\subsection{The rational face relations}

Let $\mathfrak F^+=K\langle e_{i,r}: i\in I,\ r\in\mathbb N\rangle$ be the free algebra. A generator $e_{i,r}$, called a raising mode, is odd and has degree $\mathbf e_i$. Set $E_i(z)=\sum_{r\ge0}e_{i,r}z^{-r-1}$. For a series $B$ in variables $z_1,\ldots,z_k$ with polynomial factors, $\pol B=0$ means
\[
 [z_1^{-r_1-1}\cdots z_k^{-r_k-1}]B=0
 \quad\text{for all } (r_1,\ldots,r_k)\in\mathbb N^k .
\]
Brackets extract the indicated coefficient after all polynomial factors have been multiplied out. With $s=z-w$ impose
\begin{equation}\label{eq:quadratic}
 \pol\big[A_{ji}(-s) E_i(z) E_j(w)+ A_{ij}(s) E_j(w) E_i(z)\big]=0 .
\end{equation}

For a face $F$ let its vertices in traversal order be $i_1,\ldots,i_k$, with indices taken cyclically. Write $\alpha_a:i_{a-1}\to i_a$ for the chosen arrows. For $1\le a\le k$ form the descending rotation
\[
 v_a=(i_{a-1},i_{a-2},\ldots,i_a)
\]
of length $k$. For $v=(j_1,\ldots,j_k)$ put $E_v=E_{j_1}(z_{j_1})\cdots E_{j_k}(z_{j_k})$ and $\operatorname{inv}(v)=\#\{(a,b):1\le a<b\le k,\ j_a>j_b\}$. We use $i\in F$ for a vertex and $\alpha\in F$ for a chosen edge. Set
\[
 C_a(z)=\prod_{\substack{\alpha:i\to j,\ i,j\in F,\ \alpha\notin F\\
                         j\ \mathrm{precedes}\ i\ \mathrm{in}\ v_a}}
               (z_i-z_j+w_\alpha).
\]
Both endpoints must lie on the face. Exclude only its chosen arrows. Impose
\begin{equation}\label{eq:face}
 \pol\,\mathcal E_F(z)=0,\qquad
 \mathcal E_F(z)=\sum_{a=1}^k(-1)^{\operatorname{inv}(v_a)} C_a(z) E_{v_a}.
\end{equation}
For every pair of colours and every face use all simultaneous polar coefficients. Let $I_{\rm quad}, I_{\rm face}\subset\mathfrak F^+$ be the two-sided ideals generated by the respective polar coefficients in~\eqref{eq:quadratic} and~\eqref{eq:face}. Define
\[
 \Yp=\mathfrak F^+/I_{\rm quad},\qquad
 \JJ=(I_{\rm quad}+I_{\rm face})/I_{\rm quad},\qquad
 Y_{\rm face}^+=\Yp/\JJ .
\]
Thus $\Yp$ has only the quadratic exchanges. We use the same names for modes and their classes. Choose a starting vertex $i_1$ on each face. A smaller list of coefficients is
\begin{equation}\label{eq:one}
 \left[z_{i_1}^{-m-1}\prod_{b=2}^k z_{i_b}^{-1}\right]\mathcal E_F(z)=0
 \qquad(m\in\mathbb N,\ F\in\mathcal F).
\end{equation}

Write $r_{F,m}$ for the image in $\Yp$ of the coefficient on the left of~\eqref{eq:one}. Let $\Yp_{>0}$ be the sum of the positive-dimensional components, that is, those of dimension vector $\mathbf d\ne0$.

\subsection{The raising subalgebra}\label{sec:raising}

Adjoin odd lowering modes $f_{i,r}$, $r\in\mathbb N$, and commuting even Cartan modes $\psi_{i,h}$, $h\in\mathbb Z$. The charge $\chg$ of a word is the sum of its degrees, with $\deg f_{i,r}=-\mathbf e_i$ and $\deg\psi_{i,h}=0$. Let $\tau$ reverse every word, interchange $e_{i,r}$ and $f_{i,r}$ and fix all Cartan modes. This is ordinary reversal, without a parity sign.

The quadratic mixed algebra $\widetilde Y$ has the raising relations $I_{\rm quad}$, the lowering relations $\tau I_{\rm quad}$ and the following mixed relations. Write $\Psi_i(z)=\sum_{h\in\mathbb Z}\psi_{i,h}z^{-h-1}$ and let $S$ increment the mode $r$ of the letter next to the current, so $S e_{j,r}=e_{j,r+1}$ and $S f_{j,r}=f_{j,r+1}$. For $i,j\in I$ and $r,m\in\mathbb N$ require
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 e_{i,r}f_{j,m}+f_{j,m}e_{i,r}&=[i=j]\psi_{i,r+m},\\
 A_{ji}(S-z)\Psi_i(z)e_{j,r}&=A_{ij}(z-S)e_{j,r}\Psi_i(z),\\
 A_{ji}(S-z) f_{j,r}\Psi_i(z)&=A_{ij}(z-S)\Psi_i(z)f_{j,r}.
 \end{aligned}
\end{equation}
No leading coefficient of $\Psi_i$ is fixed. A bilateral series records a coefficient at each integer exponent. Relation~\eqref{eq:mixed} is read at every integer power of the Cartan variable, without dividing bilateral series. Reversal preserves the relations and gives an anti-involution. Write $P:\mathfrak F^+\to\widetilde Y$ for the map on raising generators. Define $Y_{\rm face}$ by further imposing $I_{\rm face}$ and $\tau I_{\rm face}$. In any such quotient $D$ we write $\langle e\rangle_D$ for the subalgebra generated by the raising modes.

\begin{mainthm}[Presentation]\label{thm:main}
For each of the five quivers in Table~\ref{tab:faces}, with zero face sums and rationally independent periods, there are isomorphisms of dimension-graded $K$-algebras
\begin{equation}\label{eq:main}
 \langle e\rangle_{Y_{\rm face}}\ \xleftarrow{\ \sim\ }\ Y_{\rm face}^+
 \ \xrightarrow{\ \sim\ }\ (\mathcal H_T\otimes_A K)^\epsilon
 \ \xrightarrow{\ \sim\ }\ \mathcal W^\epsilon=\mathcal S^\epsilon .
\end{equation}
The left arrow preserves the raising modes. In dimension $\mathbf e_i$ the representation space is a point, which identifies its Hall component over $K$ with $K[x_{i,1}]$. The rightward maps send $e_{i,r}$ to the vertex Chern class polynomial $(-x_{i,1})^r$ and then to the same polynomial in the shuffle. The quadratic relations and the single sequence~\eqref{eq:one} for each face suffice in every dimension. No Chern-root difference is inverted.

The relations in~\eqref{eq:one} are minimal as individual two-sided generators modulo the quadratics. More precisely, the classes of the $r_{F,m}$, for $F\in\mathcal F$ and $m\in\mathbb N$, form a $K$-basis of
\[
 \JJ\big/\big(\Yp_{>0}\JJ+\JJ\Yp_{>0}\big).
\]
\end{mainthm}

\begin{cor}[Spherical generation]\label{cor:spherical}
Under the hypotheses of Theorem~\ref{thm:main}, the localised critical cohomological Hall algebra is spherical. Writing $\mathcal H_{T,\mathbf d}$ for its dimension-$\mathbf d$ component before localisation, we have
\[
 \mathcal H_T\otimes_A K
 =\big\langle \mathcal H_{T,\mathbf e_i}\otimes_A K
            \ \big|\ i\in I\big\rangle_{K\text{-alg}} .
\]
\end{cor}
\begin{proof}
The Hall embedding identifies the localised algebra with $\mathcal W=\mathcal S$ by~\cite[Theorems~1.1, 1.6 and Lemma~7.1]{X}. The vertex components map onto the one-root spaces $K[x_{i,1}]$ that generate $\mathcal S$. The sign twist in~\eqref{eq:main} does not affect generation, since it multiplies each homogeneous product by a sign.
\end{proof}

We call $Y_{\rm face}^+$ the \emph{positive quiver Yangian} in the mode convention of~\cite[(4.7)--(4.13)]{LY}. Section~\ref{sec:signs} compares bond signs. Corollary~\ref{cor:spherical} identifies the vertex-generated algebra in~\cite[\S10]{LY} and~\cite[\S3.7, n.~38]{L} with the full Hall algebra in this setting.

The weight hypothesis matters. On the plane take weights $(u_1,u_2,u_3)$ in every row of parallel arrows, with $\sum u_i=0$. In dimension $(1,1,1)$ the quotient of the Hall component by the $A$-span of products of one-root classes is, up to grading, $(A/(u_1u_2u_3))[x_1]$ by~\cite[(8.3)]{X}. It survives even over $K$ if the weights are $(u,-u,0)$.
\subsection{The crystal of paths}

Fix a vertex $o\in I$, called the origin. We use the canonical crystal of~\cite[\S2]{LY} and~\cite[\S3.1]{GLY}, with no truncation. Each arrow $\alpha$ belongs to two faces. Write their cyclic words starting with $\alpha$ as $\alpha P$ and $\alpha P'$. An \emph{F-term move} replaces $P$ by $P'$ or conversely in a path. Let
\[
 \mathcal C_o=\{\text{directed paths starting at }o\}/
                  \{\text{F-term moves}\},
\]
including the trivial path. An element $a=[p]$ is an \emph{atom}. Its colour $i_a$ is the terminal vertex of $p$, and its spectral coordinate is $t_a=\sum_{\alpha\in p}w_\alpha$, counting occurrences. This is well defined since the two complements have weight $-w_\alpha$. Choose rational numbers $0<\rho_\alpha<1$ with $\sum_{\alpha\in F}\rho_\alpha=2$ on every face, as in~\cite[\S7.1]{X}. The degree $d(p)=\sum_{\alpha\in p}\rho_\alpha/2$ is unchanged by a move, since both complements have degree $1-\rho_\alpha/2$. Set $[p]\le b$ if $b=[pq]$ for some continuation $q$ in traversal order. Strict extension increases degree, so this is a partial order. Finiteness of the arrow set and positivity bound the length of every path of bounded degree, hence every lower interval is finite. Write $a\parallel b$ for incomparable atoms.

Let $\mathcal J_o$ consist of the finite lower ideals $J\subset\mathcal C_o$, so that $a\le b\in J$ implies $a\in J$. Write $J+a=J\cup\{a\}$ and $J-a=J\setminus\{a\}$. The addable and removable atoms of colour $i$, and the graded space with basis indexed by the ideals, are
\[
 \begin{aligned}
 \Add_i(J)&=\{a\notin J:i_a=i,\ J+a\in\mathcal J_o\},\\
 \Rem_i(J)&=\{a\in J:i_a=i,\ J-a\in\mathcal J_o\},\\
 V_o&=\bigoplus_{J\in\mathcal J_o}K\ket{J},\qquad
 \deg\ket{J}=\sum_{a\in J}\mathbf e_{i_a}.
 \end{aligned}
\]
The parity of $\ket{J}$ is $|J|$ modulo two. The vacuum is $\ket{\varnothing}$. The only atom addable to it is the trivial path of colour $o$ and coordinate zero.

For $a\parallel b$ define a factor $k_{ab}$, and for $a\in\Add_i(J)$ define a transition coefficient $E(J,a)$, by
\begin{equation}\label{eq:edges}
 k_{ab}=(-1)^{[i_a>i_b]}
 \frac{A_{i_a i_b}(t_a-t_b)}{(t_a-t_b)^{[i_a=i_b]}},
 \qquad E(J,a)=\prod_{\substack{b\in J\\b\parallel a}} k_{ab}.
\end{equation}
We compare two maps out of $\mathfrak F^+$. The shuffle map $\Phi:\mathfrak F^+\to\mathcal S^\epsilon$ sends $e_{i,r}$ to $(-x_{i,1})^r$ in $\mathcal S^\epsilon$. The crystal map $\rho_o:\mathfrak F^+\to\operatorname{End}_K(V_o)$ acts by
\begin{equation}\label{eq:raise}
 \rho_o(e_{i,r})\ket{J}
   =\sum_{a\in\Add_i(J)}t_a^r E(J,a)\ket{J+a},\qquad 0^0=1.
\end{equation}
Only finitely many atoms are addable, since each nontrivial one is a one-arrow extension of an atom of $J$. Lemma~\ref{lem:resonance} shows that the factors in~\eqref{eq:edges} are defined and nonzero. This choice of basis avoids square roots of residues.

By Lemma~\ref{lem:exchange}, $\rho_o$ induces an action $\widetilde\rho_o$ of the unreduced positive algebra $\Yp$. We use the positive part of the Li--Yamazaki criterion~\cite[(4.34)]{LY} to define the \emph{crystal-reduced positive half} by
\[
 Y^+_{\mathrm{crys},o}(Q,W):=\widetilde Y^+/\ker\widetilde\rho_o
   \ \cong\ \mathfrak F^+/\ker\rho_o .
\]
Here $\ker\widetilde\rho_o$ is the largest two-sided ideal acting by zero on every state of $V_o$.

\begin{mainthm}[The positive half under the Li--Yamazaki crystal criterion]\label{thm:kernel}
For every quiver in Table~\ref{tab:faces} under the weight assumptions of Theorem~\ref{thm:main} and every origin $o\in I$,
\begin{equation}\label{eq:kernels}
 \ker\rho_o=\ker\Phi=I_{\rm quad}+I_{\rm face}.
\end{equation}
In particular, there are canonical isomorphisms of dimension-graded $K$-algebras
\[
 Y^+_{\mathrm{crys},o}(Q,W)\ \cong\ Y^+_{\rm face}
 \ \cong\ (\mathcal H_T\otimes_A K)^\epsilon
 \ \cong\ \mathcal S^\epsilon .
\]
The first map fixes each raising mode $e_{i,r}$. Its Hall and shuffle images are both $(-x_{i,1})^r$. Thus $Y_{\rm face}^+$ acts faithfully for every $o$.
\end{mainthm}

We also write $\rho_o$ for the induced action of $Y_{\rm face}^+$. Testing only the vacuum gives a different kernel. For example, $e_{j,0}$ kills the vacuum for $j\ne o$, although its shuffle value is the nonzero constant in dimension $\mathbf e_j$.

\begin{mainthm}[The positive vacuum module]\label{thm:vac}
For the five quivers under the weight assumptions of Theorem~\ref{thm:main} and for every $o\in I$, the action on the vacuum induces an isomorphism of dimension-graded left $Y_{\rm face}^+$-modules
\begin{equation}\label{eq:vac}
 M_o:=Y_{\rm face}^+\Big/
 \sum_{\substack{j\in I,\ r\in\mathbb N\\(j,r)\ne(o,0)}}
       Y_{\rm face}^+ e_{j,r}
 \ \xrightarrow{\ \sim\ }\ V_o,\qquad
 [y]\longmapsto \rho_o(y)\ket{\varnothing}.
\end{equation}
For commuting variables $q_i$, write $\mathbf q^{\mathbf d}=\prod_i q_i^{d_i}$.
Then
\[
 \sum_{\mathbf d\in\mathbb N^I}\dim_K(M_o)_{\mathbf d}\,\mathbf q^{\mathbf d}
     =\sum_{J\in\mathcal J_o}\prod_{a\in J}q_{i_a}.
\]
\end{mainthm}

The distinction between~\eqref{eq:kernels} and~\eqref{eq:vac} is essential. The two-sided kernel can be detected on sets of mutually incomparable atoms far from the origin. To determine the left ideal in~\eqref{eq:vac} we have to control which individual atoms can be added at each stage.

\subsection{Extension to the mixed relations}\label{sec:bound}

Write $\varphi_{ij}(s)=A_{ij}(s)/A_{ji}(-s)$. Fix a nonzero rational number $C$. For $i\in I$ define
\begin{equation}\label{eq:cartan}
 B_i(J,z)=\left(1+\frac C z\right)^{[i=o]}
                 \prod_{b\in J}\varphi_{i i_b}(z-t_b).
\end{equation}
Use the expansion at infinity including its polynomial part. For $a\in\Add_i(J)$ let $R(J,a)$ be the residue of $B_i(J,z)\,dz$ at $t_a$. For a $K$-vector space $V$ put
\[
 V((z^{-1}))=\left\{\sum_{h\le H}v_h z^h:H\in\mathbb Z,\ v_h\in V\right\}.
\]
We call a module \emph{restricted} if $\Psi_i(z)w\in V((z^{-1}))$ for all $i\in I$ and $w\in V$. The upper bound may depend on $w$.

\begin{mainthm}[The mixed crystal module]\label{thm:mixed}
Under the assumptions of Theorem~\ref{thm:kernel}, the action~\eqref{eq:raise} extends to a simple $Y_{\rm face}$-module by
\begin{equation}\label{eq:lower}
 \begin{aligned}
 \Psi_i(z)\ket{J}&=B_i(J,z)\ket{J},\\
 f_{i,m}\ket{J}&=\sum_{a\in\Rem_i(J)} t_a^m
       \frac{R(J-a,a)}{E(J-a,a)}\ket{J-a}\qquad(m\ge0).
 \end{aligned}
\end{equation}
All legal removal amplitudes at $m=0$ are nonzero. Up to ordinary module isomorphism this is the unique nonzero cyclic module generated by a vector $v$ satisfying
\[
 e_{j,r}v=0\quad ((j,r)\ne(o,0)),\qquad f_{i,m}v=0,\qquad
 \Psi_i(z)v=B_i(\varnothing,z)v
\]
for all indicated modes, among restricted modules.
\end{mainthm}
\subsection{Shapovalov forms before the face relations}\label{sec:forms}

We now make precise the second proposal in~\cite[\S4.4]{LY}. Fix a tuple $\Lambda=(\Lambda_i(z))_{i\in I}$ of Laurent series over $K$ at infinity. A highest vector of weight $\Lambda$ in a module for $\widetilde Y$ is a nonzero vector $\Omega$ with
\[
 f_{i,m}\Omega=0,\qquad \Psi_i(z)\Omega=\Lambda_i(z)\Omega
 \qquad(i\in I,\ m\in\mathbb N).
\]
We follow the convention of Proch\'azka~\cite[\S4.1, (4.1)--(4.4)]{P}, in which the positive half creates the states. Suppose the module is graded by charge, with $\Omega$ of degree zero and degree-zero part $K\Omega$. Write $[\Omega]$ for the coefficient of $\Omega$ in the degree-zero projection. In a \emph{restricted} cyclic module of this kind, define the normalised Shapovalov form on $u,v\in\Yp$ by
\begin{equation}\label{eq:shap}
 H_\Lambda(u,v)=[\Omega]\,\tau(u)v\Omega .
\end{equation}
We evaluate positive words via the homomorphism induced by $P$ from Section~\ref{sec:raising}. The quadratic relations ensure independence of the representatives. In Section~\ref{sec:verma} we construct a restricted module on the vector space $\Yp$ with $\Omega=1$. We prove that all restricted realisations with the same weight give the same form. Contravariance on a module means $H(aw,w')=H(w,\tau(a)w')$ for all $a\in\widetilde Y$ and module vectors $w,w'$.

For a bilinear form $H$ on a space $M$ put $\Rad H=\{v\in M:H(u,v)=0\text{ for all }u\in M\}$. We also use a form with values in a ring of Cartan parameters. Write $p_i[h]=[z^h]\Psi_i(z)=\psi_{i,-h-1}$. For each $L\in\mathbb N$ take independent variables $b_{i,h}$ and set
\[
 \mathcal B_L=K[b_{i,h}:i\in I,\ h\in\mathbb Z,\ h\le L],\qquad
 \mathbb B_i^{(L)}(z)=\sum_{h\le L}b_{i,h}z^h .
\]
The transition from $L+1$ to $L$ sets all $b_{i,L+1}$ to zero. Denote the inverse limit by $\widehat{\mathcal B}$. Taking~\eqref{eq:shap} over each $\mathcal B_L$ with the weight $\mathbb B^{(L)}$ defines
\[
 H_{\rm univ}:\Yp\times\Yp\longrightarrow\widehat{\mathcal B},
 \qquad H_{\rm univ}(u,v)=\big(H_{\mathbb B^{(L)}}(u,v)\big)_{L\ge0}.
\]
Compatibility and a description by projection onto the Cartan modes are proved below. Write $\widetilde\Phi:\Yp\to\mathcal S^\epsilon$ for the map induced by $\Phi$, and $\Lambda_i^o(z)=B_i(\varnothing,z)$ for the crystal weight of~\eqref{eq:cartan}.

\begin{mainthm}[Shapovalov reduction]\label{thm:shap}
Under the hypotheses of Theorem~\ref{thm:kernel}, the restricted forms above are symmetric. On the quadratic positive algebra,
\begin{equation}\label{eq:allkernels}
 \Rad H_{\rm univ}=\JJ=\ker\widetilde\Phi=\ker\widetilde\rho_o
 \qquad(o\in I).
\end{equation}
Thus the positive half obtained by Shapovalov reduction satisfies
\begin{equation}\label{eq:allquotients}
 Y^+_{\rm Shap}:=\Yp/\Rad H_{\rm univ}
 \ \cong\ Y^+_{\mathrm{crys},o}(Q,W)
 \ \cong\ Y_{\rm face}^+
 \ \cong\ (\mathcal H_T\otimes_A K)^\epsilon
\end{equation}
with the maps on generators of Theorem~\ref{thm:kernel}. For scalar weights one has
\begin{equation}\label{eq:irr}
 \JJ\subseteq\Rad H_\Lambda,\qquad
 \Rad H_\Lambda=\JJ\ \Longleftrightarrow\ \Lambda_i(z)\notin K(z)\text{ for every }i\in I .
\end{equation}
For a crystal with origin $o$ the radical is the left ideal
\begin{equation}\label{eq:core}
 L_o:=\Rad H_{\Lambda^o}=\JJ+
 \sum_{\substack{j\in I,\ r\ge0\\(j,r)\ne(o,0)}}\Yp e_{j,r},
 \qquad \{u\in\Yp:u\Yp\subseteq L_o\}=\JJ .
\end{equation}
In particular $\JJ$ is the largest two-sided ideal contained in $L_o$, and $L_o$ is strictly larger.
\end{mainthm}

Equivalently, $u\in\JJ$ if and only if $H_{\Lambda^o}(a,ub)=0$ for every $a,b\in\Yp$. Thus testing all states at one crystal weight recovers the universal relations. Already in degree one the distinction is visible. By the first exchange in~\eqref{eq:mixed} the crystal vacuum gives
\[
 H_{\Lambda^o}(e_{i,m},e_{j,r})=C\,[i=j=o]\,[m=r=0].
\]
For example $e_{o,1}$ pairs to zero with every one-letter word even though its one-variable shuffle is $-x_{o,1}$. Theorem~\ref{thm:shap} also requires a bound on the Cartan exponents for each vector. The next result shows what happens if only the highest vector satisfies this condition.

\begin{mainthm}[Necessity of a restriction on the Cartan action]\label{thm:bilateral}
Under the hypotheses of Theorem~\ref{thm:main}, for each row there is a finite-dimensional graded simple $\widetilde Y$-module generated by a highest vector $\Omega$ of rational weight $\Lambda$, with a nondegenerate contravariant form and a face coefficient $R$ for which
\[
 [\Omega]\tau(R)R\Omega\ne0 .
\]
The Cartan action on this module is bilateral and fails the restriction of Section~\ref{sec:bound}. At the same highest weight the restricted form has $H_\Lambda(R,R)=0$.
\end{mainthm}

\subsection{The comparison without a potential}

The part of the argument comparing the universal form with the shuffle map only uses the quadratic algebra. It applies even when the weights of parallel arrows coincide.

\begin{mainthm}[Universal reduction for loopless quivers]\label{thm:universal}
Let $Q$ be any finite quiver with ordered vertices and no loops, over a field $K$ of characteristic zero. Assign arbitrary $w_\alpha\in K$ to its arrows. Use the shuffle and sign in~\eqref{eq:shuffle}--\eqref{eq:twist} and the quadratic relations~\eqref{eq:quadratic}, \eqref{eq:mixed} with all root generators odd. Retain all polynomial factors and impose no Cartan normalisation. For the restricted forms of Section~\ref{sec:forms},
\[
 \Rad H_{\rm univ}=\ker\widetilde\Phi,\qquad
 \Yp/\Rad H_{\rm univ}\ \xrightarrow{\ \sim\ }\ \mathcal S^\epsilon,
 \qquad e_{i,r}\longmapsto(-x_{i,1})^r .
\]
For every Laurent highest weight $\Lambda$, the scalar radical contains this kernel, with equality precisely when $\Lambda_i(z)\notin K(z)$ for every $i$.
\end{mainthm}

\subsection{The spherical comparison for del Pezzo surfaces}\label{sec:surface}

Theorem~\ref{thm:universal} identifies the universal quotient with $\mathcal S^\epsilon$. We determine its image in the signed critical Hall algebra for the del Pezzo presentations of~\cite[\S1.1]{X}, without any assumption on faces or periods.

Let $S$ be a smooth connected complex projective surface with ample anticanonical bundle $K_S^{-1}$. Take a basic directed tilting bundle $E=\bigoplus_{i\in I}E_i$ with $|I|\ge2$. The $E_i$ are pairwise nonisomorphic and indecomposable, $E$ generates $D^b(\operatorname{Coh} S)$ as a thick subcategory, $\operatorname{Ext}^{>0}_S(E,E)=0$ and the Gabriel quiver $Q'$ of $B=\operatorname{End}_S(E)^{\rm op}$ is acyclic. Assume in addition that
\[
 \operatorname{Ext}^j_S(E,E\otimes K_S^{-1})=0\qquad(j>0).
\]
Order $I$ and present $B=\mathbb C Q'/\mathfrak a$ by lifting a basis of $\operatorname{rad} B/(\operatorname{rad} B)^2$ at each pair of vertices. For the arrow ideal $\mathfrak m$ of $\mathbb C Q'$, choose generators $R_c$ of $\mathfrak a$ with fixed endpoints representing a basis of $\mathfrak a/(\mathfrak m\mathfrak a+\mathfrak a\mathfrak m)$. For each $R_c$ from $j$ to $i$ add an arrow $c:i\to j$. Denote the resulting quiver by $Q$ and let $W$ be the cyclic class of $\sum_c cR_c$ in the path algebra, with products read from right to left. The acyclicity of $Q'$ excludes loops in $Q$, since the relations involve paths of length at least two.

Let $T$ act diagonally on arrow values, with weight sum zero on every cyclic monomial occurring in $W$. Keep $A$, $K$ and $\mathcal H_T$ as above. Use the presentation with stable point modules from~\cite[\S\S1.3--1.4]{X}. The rotation of the tilting bundle to this presentation preserves $(Q,W)$ and the ranks $\mathbf r=(\operatorname{rk} E_i)_{i\in I}$. For the rotated bundle $E'$ and the skyscraper sheaf $\mathbb C_p$ at $p\in S$, put $P_p=\operatorname{Hom}_S(E',\mathbb C_p)$. The action on $S$ is determined by $P_{\tau p}\simeq\tau P_p$ for $\tau\in T$. Give $K_S$ the cotangent linearisation. On the finite free $A$-module $M=H_T^*(S,\mathbb Q)$ put
\begin{equation}\label{eq:det}
 \kappa=c_1^T(K_S),\qquad m_\kappa(v)=\kappa\smile v,\qquad
 \Delta=\det_A(m_\kappa:M\to M).
\end{equation}
For a homomorphism $\eta:A\to k$ to a field, set
\[
 \mathcal H_k=\mathcal H_T\otimes_A k,\qquad
 \mathcal H_k^{\rm sph}
 =\big\langle(\mathcal H_k)_{\mathbf e_i}\mid i\in I\big\rangle_{k\text{-alg}} .
\]
We generate the spherical subalgebra inside the fibre. With weights $\eta(w_\alpha)$, construct the quadratic positive algebra $\Yp_k$ and the restricted universal form $H_{{\rm univ},k}$ over $k$ as in Theorem~\ref{thm:universal}. Write $Y^+_{{\rm Shap},k}(Q)=\Yp_k/\Rad H_{{\rm univ},k}$.

\begin{mainthm}[Spherical comparison for del Pezzo quivers]\label{thm:surface}
For the presentations of Section~\ref{sec:surface} and every field specialisation $\eta:A\to k$, the vertex Chern classes give a dimension-graded isomorphism and inclusion
\begin{equation}\label{eq:sphericalmap}
 Y^+_{{\rm Shap},k}(Q)
 \ \xrightarrow{\ \sim\ }\ (\mathcal H_k^{\rm sph})^\epsilon
 \ \lhook\joinrel\longrightarrow\ \mathcal H_k^\epsilon,
 \qquad e_{i,m}\longmapsto(-x_{i,1})^m .
\end{equation}
The composite is surjective if and only if $\eta(\Delta)\ne0$. If $\eta(\Delta)=0$, no dimension-graded algebra homomorphism from this positive half onto $\mathcal H_k^\epsilon$ exists. Over $K=\operatorname{Frac}(A)$ we have
\[
 Y^+_{{\rm Shap},K}(Q)\ \cong\
 \bigl(\mathcal H_T^{\rm sph}\otimes_A K\bigr)^\epsilon,
 \qquad
 \mathcal H_T^{\rm sph}
 =\big\langle\mathcal H_{T,\mathbf e_i}\mid i\in I\big\rangle_{A\text{-alg}} .
\]
\end{mainthm}
\begin{proof}
The Hall embedding of~\cite[Theorem~1.1]{X} remains injective after base change to $k$. Its product is~\eqref{eq:shuffle} with the specialised weights, since the subobject comes first and the arrow characters act on values. In dimension $\mathbf e_i$ the representation space is a point and the embedding identifies the entire component with $k[x_{i,1}]$. Thus it maps $\mathcal H_k^{\rm sph}$ isomorphically onto the shuffle generated by these one-root spaces. Twist both products by~\eqref{eq:twist} and compose the inverse of this restriction with Theorem~\ref{thm:universal}. This gives~\eqref{eq:sphericalmap}.

The twist preserves the span of vertex words, so~\cite[Theorem~1.2]{X} gives the criterion for surjectivity. Every dimension-graded homomorphism sends each $e_{i,m}$ into the component of dimension $\mathbf e_i$. Since these modes generate the source, the image lies in $(\mathcal H_k^{\rm sph})^\epsilon$. Finally, flatness of localisation identifies $\mathcal H_K^{\rm sph}$ with $\mathcal H_T^{\rm sph}\otimes_A K$.
\end{proof}

One can test surjectivity at the fixed locus. For each connected component $F$ of $S^T$, write $\lambda_F\in A$ for the first Chern class of the character on $K_S|_p$ for $p\in F$. The character is constant along $F$. By~\cite[(1.12)]{X},
\[
 \Delta=\prod_{F\in\pi_0(S^T)}\lambda_F^{\,\dim_{\mathbb Q}H^*(F,\mathbb Q)} .
\]
When the fixed points are isolated, the two tangent weights $\alpha_p,\beta_p$ at $p$ give $\lambda_{\{p\}}=-\alpha_p-\beta_p$. Thus~\eqref{eq:sphericalmap} is surjective over $K$ exactly when $\alpha_p+\beta_p\ne0$ at every fixed point.

\begin{cor}[Non-toric del Pezzo surfaces]\label{cor:nontoric}
Under the hypotheses of Theorem~\ref{thm:surface}, suppose $K_S^2\le5$. Then $\Delta=0$ and the inclusion in~\eqref{eq:sphericalmap} is strict over every field $k$ as above. In particular
\[
 \mathcal H_T^{\rm sph}\otimes_A K
 \ \subsetneq\ \mathcal H_T\otimes_A K .
\]
For an indeterminate $t$ there is a $k$-linear isomorphism, ignoring cohomological degrees,
\begin{equation}\label{eq:pointquotient}
 (\mathcal H_k)_{\mathbf r}\big/(\mathcal H_k^{\rm sph})_{\mathbf r}
 \ \cong\ \bigl(H^*(S,\mathbb Q)/(c_1(K_S))\bigr)\otimes_{\mathbb Q} k[t].
\end{equation}
\end{cor}
\begin{proof}
By~\cite[Theorem~1.8]{X} there are vertex characters $\rho_i$ with $\chi_\alpha=\rho_j\rho_i^{-1}$ for every arrow $\alpha:i\to j$. Arrow scaling is thus a change of basis at the vertices and fixes every point of $S$. The cotangent linearisation gives $M=A\otimes_{\mathbb Q}H^*(S,\mathbb Q)$ and $\kappa=1\otimes c_1(K_S)$. Multiplication by $\kappa$ is nilpotent, so $\Delta=0$. The strict inclusion follows from Theorem~\ref{thm:surface}.

The point modules $P_p$ have dimension $\mathbf r$. By~\cite[Theorem~1.2, (1.11)]{X} the quotient by vertex words in that dimension over $A$ is $(M/\kappa M)[t]$ up to a grading shift. The image of the vertex words after tensoring with $k$ spans precisely $(\mathcal H_k^{\rm sph})_{\mathbf r}$. Right exactness and the description of $M$ therefore give~\eqref{eq:pointquotient}. The class represented after dimensional reduction by the closure of the family of point modules~\cite[(1.9)]{X} maps to $1$. It survives because $c_1(K_S)$ has positive degree.
\end{proof}

For example, let $S=\mathrm{dP}_h$ be the blow-up of $\mathbb P^2$ at $h$ points in del Pezzo position, $4\le h\le8$. Each blow-up adds one exceptional class in degree two. Thus $H^*(S,\mathbb Q)$ has dimensions $1,h+1,1$ in degrees $0,2,4$ and vanishes in odd degrees. Since $K_S^2=9-h>0$, the ideal generated by $c_1(K_S)$ removes one dimension in degree two and all of degree four. The unit and $h$ degree-two classes survive, so the right side of~\eqref{eq:pointquotient} is a direct sum of $h+1$ copies of $k[t]$.

The same vertex characters describe the dependence of the positive half on the weights. Put $s_i=c_1(\rho_i)$ and distinguish the modes at zero weights and at $w_\alpha=s_j-s_i$ by superscripts $0$ and $w$, respectively. Over $K$ the isomorphism from the former Shapovalov quotient to the latter sends
\[
 e^{0}_{i,m}\ \longmapsto\
 \sum_{\ell=0}^m\binom{m}{\ell}(-s_i)^{m-\ell}e^{w}_{i,\ell}.
\]
Indeed, substituting $x_{i,a}+s_i$ for every $x_{i,a}$ in the unweighted shuffle changes the arrow factor $y-x$ to $y-x+w_\alpha$ and preserves all same-colour differences. This intertwines the two products as in~\cite[(1.27)]{X}, with inverse translation by $-s_i$. Applying Theorem~\ref{thm:universal} to $(-x_{i,1})^m$ gives the formula.

The comparison in Theorem~\ref{thm:surface} uses only the restricted Shapovalov reduction. We return to Table~\ref{tab:faces} for the explicit face relations and the comparison with the crystal.

\paragraph{Order of the proofs.}
Sections~\ref{sec:face} and~\ref{sec:transport} prove the presentation in Theorem~\ref{thm:main}. Section~\ref{sec:examples} gives explicit currents. Section~\ref{sec:bases} treats specialisation, bases and characters. The paths in Section~\ref{sec:paths} give minimality in Section~\ref{sec:minimal} and lead to Theorems~\ref{thm:kernel}, \ref{thm:vac} and~\ref{thm:mixed} in Sections~\ref{sec:action}--\ref{sec:mixed}. Sections~\ref{sec:verma} and~\ref{sec:radical} prove Theorem~\ref{thm:universal} and deduce Theorem~\ref{thm:shap}. Section~\ref{sec:signs} compares bond conventions. Section~\ref{sec:bilateral} proves Theorem~\ref{thm:bilateral}.
\section{A face in the quadratic quotient}\label{sec:face}

\subsection{Decorated words}
In Sections~\ref{sec:face}--\ref{sec:examples} we work with the untwisted shuffle product~\eqref{eq:shuffle}. Fix a dimension vector $\mathbf d$ and let $w=(j_1,\ldots,j_m)$ run over words with $d_i$ occurrences of each colour $i$. Label the occurrences of each colour from left to right, and write $y_p=x_{j_p,a}$ if position $p$ is the $a$th occurrence of $j_p$. A \emph{decorated word} is an element of the summand $P_{\mathbf d}[w]$ in the direct sum over these $w$. Concatenate words by shifting the labels of the second word past those of the first, separately in each colour, and multiplying the decorations. The evaluation of $f[w]$ is
\[
 \sum_{\sigma\in\prod_i\mathfrak S_{d_i}}
 \sigma\left(f\prod_{1\le p<q\le m}\zeta_{j_pj_q}(y_p,y_q)\right).
\]
Indeed, iterating~\eqref{eq:shuffle} assigns all labels to positions of matching colour, each assignment once.

The following linear change of basis converts the signed shuffle map $\Phi$ into this evaluation. Let $\operatorname{inv}(w)$ count pairs $p<q$ with $j_p>j_q$. Send
\[
 e_{j_1,r_1}\cdots e_{j_m,r_m}\ \longmapsto\
 (-1)^{\operatorname{inv}(w)}
 \prod_{p=1}^m(-y_p)^{r_p}[w].
\]
The signs from twisting successive products in~\eqref{eq:twist} give precisely this inversion sign. Under concatenation the extra sign depends only on the two dimension vectors. Thus the map takes the two-sided ideal generated by any set of dimension-homogeneous relations onto the ideal generated by their images.

A polynomial in the current variable at position $p$ acts on the decoration by substituting $-y_p$, since $[z^{-r-1}]z^bE_i(z)=e_{i,r+b}$ for $r,b\ge0$. When every colour in a relation occurs once, each variable is attached to a fixed colour across all terms. Varying the polar indices then supplies all polynomial multiples of the image of its zero-mode coefficient.

Let $\mathcal Q$ be the ideal generated by the images of~\eqref{eq:quadratic}. For distinct colours $i,j$ with one variable each, write
\[
 L_\alpha=x_j-x_i+w_\alpha\quad(\alpha:i\to j),\qquad
 L_{ij}=\prod_{\alpha:i\to j}L_\alpha .
\]
The two inversion signs are opposite, so~\eqref{eq:quadratic} becomes
\begin{equation}\label{eq:swap}
 L_{ji}[ij]=L_{ij}[ji]\pmod{\mathcal Q}.
\end{equation}
The values of $[ij]$ and $[ji]$ are $L_{ij}$ and $L_{ji}$. At least one is $1$ because the quivers have no oppositely directed arrows. Hence~\eqref{eq:swap} and its polynomial multiples span the two-letter kernel. For the repeated colour $i$, the value of $p(x,y)[ii]$ is $(p(x,y)-p(y,x))/(y-x)$. The images of the mode anticommutators span exactly the symmetric polynomials in $x,y$, which again gives the whole kernel. In this case arbitrary nonsymmetric multiples need not be relations.

\subsection{Exchanging two cuts of a face}
Fix a face $F$ as in~\eqref{eq:face}, with colour set $J=\{i_1,\ldots,i_k\}$. Write $x_i$ for the unique variable of colour $i\in J$. Let $H$ be the product of $L_\alpha$ over the arrows with both ends in $J$ other than the chosen face arrows. Set $\ell_a=L_{\alpha_a}$ and abbreviate $C_a(-x)$ to $C_a$ in decorated words. For any order $w$ of $J$, let $M_w$ be the product of factors for arrows within $J$ whose tail precedes their head in $w$. This is the shuffle value of $[w]$. The rotation $v_a$ has exactly one chosen arrow pointing forward, namely $\alpha_a$. Thus
\begin{equation}\label{eq:payment}
 X_a=C_a[v_a],\qquad C_a M_{v_a}=H\ell_a,\qquad R_F=\sum_{a=1}^k X_a.
\end{equation}
The sign in~\eqref{eq:face} cancels the inversion sign in our change of basis. Thus $R_F$ is the image of the coefficient with all indices zero. The coefficient $C_a$ includes every extra arrow pointing backward, even a chord. Since $\sum_a\ell_a=0$, the face relation evaluates to zero.

\begin{lem}\label{lem:cuts}
In the word space on $J$ modulo $\mathcal Q$ one has
\[
 \ell_b X_a=\ell_a X_b,\qquad \ell_b R_F=0\quad(1\le a,b\le k).
\]
Consequently the coefficients specified in~\eqref{eq:one} generate all the coefficients of~\eqref{eq:face} modulo the quadratic relations.
\end{lem}

\begin{proof}
In this dimension vector all colours are distinct, so the quadratic subspace is closed under arbitrary labelled polynomial multiples. For $a\ne b$, require all chosen arrows except $\alpha_a,\alpha_b$ to point backward in the word. These inequalities give two chains, possibly with one of length one. Both $v_a$ and $v_b$ are interleavings of the chains. Pass from one to the other by adjacent swaps between the chains, for instance by successively moving the next required letter to the front of the remaining list.

For each intermediate word $w$ decorate $[w]$ by the product of the factors in $H\ell_a\ell_b$ left over after removing those in $M_w$. This removal is by arrow labels, so uses no division in the coefficient ring. At an adjacent swap the factors for all other pairs are unchanged. The two decorations are a common product times $L_{ji}$ and $L_{ij}$, respectively. Equation~\eqref{eq:swap} equates the decorated words. By~\eqref{eq:payment} the endpoints are $\ell_b X_a$ and $\ell_a X_b$. Summation over $a$ proves the second identity.

The equations $\ell_b=0$ for $2\le b\le k$ give $x_{i_a}=x_{i_1}-\sum_{b=2}^a w_{\alpha_b}$ for $2\le a\le k$. The remaining equation follows from the zero face sum. Hence every decoration of $R_F$ reduces modulo $\mathcal Q$ to a polynomial in $x_{i_1}$ times $R_F$. The powers of $-x_{i_1}$ give precisely~\eqref{eq:one}.
\end{proof}

\begin{lem}\label{lem:syzygy}
In the polynomial ring on $J$, or in a formal power series ring at any labelled point with additional outside variables allowed, suppose $\sum_a d_a\ell_a=0$. Then
\begin{equation}\label{eq:straighten}
 \sum_a d_a X_a \equiv d_k R_F\pmod{\mathcal Q},
\end{equation}
where in a completion the relations have coefficients in that ring.
\end{lem}

\begin{proof}
Subtract $d_k$ from every coefficient. The first $k-1$ entries now give a syzygy on $\ell_1,\ldots,\ell_{k-1}$. These affine linear forms are independent coordinates after a change of variables, since deleting one edge leaves a path. They form a regular sequence in the polynomial ring and at any completed point where all vanish. At every other completed point one of them is a unit. In either case the first syzygies are generated by the Koszul pairs, by exactness of the Koszul complex in positive degrees (in the unit case it is contractible). Each pair has entries $\ell_b,-\ell_a$ in slots $a,b$ and zero elsewhere. Its contribution $\ell_bX_a-\ell_aX_b$ vanishes by Lemma~\ref{lem:cuts}.
\end{proof}
\section{Transport of the face ideal}\label{sec:transport}

\subsection{The multiplicative input}
We prove the shuffle assertion of Theorem~\ref{thm:main}. The local exponential substitution in~\cite[Lemma~7.1]{X} compares the images of the two shuffle maps. Here we need to compare the relations themselves. In a fixed dimension the substitution gives a linear isomorphism on completed word spaces, with a multiplier that depends on the word. We first check its effect on a relation placed inside a longer word, and then use Lemma~\ref{lem:syzygy} to identify the transformed face generators.

The minimality assertion will follow from the path calculation in Section~\ref{sec:minimal}. For the presentation it suffices to work over $\mathbb C$. Indeed the calculations are defined over the subfield generated over $\mathbb Q$ by the finitely many weights. Embed this subfield in $\mathbb C$ using a transcendence basis. Kernels and the linear spans of two-sided consequences commute with field extension, and equality descends by faithful flatness.

We verify the tiling and parameter conditions in Negu\c{t}'s presentation. In the universal cover of the torus, call a directed path obtained by deleting one arrow from a face a \emph{broken wheel}. The deleted arrow is its \emph{interface}. A tiling is \emph{shrubby} if, for any two distinct directed paths with the same endpoints in this cover, at least one contains a broken wheel whose interface lies in the closed region between the paths~\cite[Definitions~1.3--1.5]{N}. The signs of the faces supply the required two colours. By~\cite[Definition~4.2 and Lemma~4.3]{N} it suffices to assign real numbers $0<\rho_\alpha<1$ to the arrows such that
\[
 \sum_{\alpha\in F}\rho_\alpha=2\quad(F\in\mathcal F),\qquad
 \sum_{\alpha\text{ incident to }i}(1-\rho_\alpha)=2\quad(i\in I).
\]
Such assignments for all five rows are given in~\cite[\S7.1, pp.~29--30]{X} and reproduced in Section~\ref{sec:paths}.

For this comparison let $t_\alpha=\exp(-\lambda w_\alpha)$ be the multiplicative parameter of an arrow, with $\lambda\in\mathbb C^\times$. The product around every face is one. Require
\begin{equation}\label{eq:period}
 \operatorname{Re}(\lambda c)\ne0
 \quad\text{for every nonzero integral combination $c$ of the periods}.
\end{equation}
On the unit circle this eliminates only countably many points. Paths from a common lift to distinct lifts of the same vertex differ by a nonzero deck displacement. Their sums of weights differ by such a $c$, so the two products of parameters have different absolute values. This is the separation in~\cite[Assumption~1.7]{N}.

The multiplicative word space is defined as in Section~\ref{sec:face}, with Laurent polynomial decorations in variables $Z_{i,b}$ and integer mode indices. A mode of index $r$ gives $Z_{i,b}^r$. For a pair of positions of colours $i,j$ in that order, the evaluation uses
\begin{equation}\label{eq:mult}
 \zeta^\times_{ij}(Z,Z')=
 \frac{\prod_{\alpha:i\to j}(1-t_\alpha Z/Z')}{(1-Z/Z')^{[i=j]}} .
\end{equation}
Fix a face as in~\eqref{eq:face}. Within this calculation $Z_a$ denotes its unique variable of colour $i_a$ and $t_a=t_{\alpha_a}$ denotes an arrow parameter. With $Z_0=Z_k$, put
\[
 q_a=1-t_a Z_{a-1}/Z_a,\qquad
 g_a=\frac{Z_1t_2\cdots t_a}{Z_a}\quad(1\le a\le k),\qquad g_0=g_k.
\]
The face product condition gives $g_0t_1Z_0/Z_1=1=g_1$. Hence $g_{a-1}q_a=g_{a-1}-g_a$ for every $1\le a\le k$. Let $C_a^\times$ be the product defining $C_a$ with the factor for $\alpha:i_b\to i_c$ replaced by $1-t_\alpha Z_b/Z_c$.

By Negu\c{t}'s theorem~\cite[Theorem~1.13]{N}, the kernel of the multiplicative word evaluation is generated by the two-letter kernels and Laurent decorations of
\begin{equation}\label{eq:multface}
 R_F^\times=\sum_{a=1}^k g_{a-1} C_a^\times [v_a]
\end{equation}
over all faces. To check the conventions, observe that the symmetrisation divided by the two block factorials in~\cite[(2.1)]{N} counts each labelled split once. The homomorphism of~\cite[(2.3)]{N} is thus the evaluation above on generators and products. The theorem applies after the quadratic quotient~\cite[(1.6)--(1.7)]{N}. Its quadratic generators lie in the two-letter kernels, and these kernels already vanish under evaluation. Consequently we may include the full two-letter kernels when lifting the presentation back to free words.

In~\cite[(1.15)]{N} the summand starting at $i_{a-1}$ has order $v_a$ and initial factor $g_{a-1}$, with index $k$ used in place of zero. Distinct colours remove the diagonal signs. The reversed pair factors supply all backward arrows. For each consecutive pair the denominator cancels the factor of its chosen arrow, so the only remaining factors are those of $C_a^\times$. The modes range over all integers and coefficient extraction supplies every Laurent monomial decoration. One can retain the units $\alpha_{ij}(Z/Z')^{s_{ij}}$ of~\cite[(1.5)]{N} throughout. Multiplying each word by its product of ordered pair units intertwines the two evaluations. On a face the extra reversed units in the coefficients then give both orientations of each pair, hence the same invertible factor for all rotations. For an exterior position the product of its units against the whole face is likewise independent of the rotation. Thus suppressing the units has no effect on the presentation. The reduction to one sequence in Lemma~\ref{lem:cuts} is the additive counterpart of~\cite[Remark~3.8]{N}.

\subsection{A change of variables at every multiset}
Fix a dimension $\mathbf d$. For either evaluation the free word space in this degree is a sum of copies of $P_{\mathbf d}$, one per colour order. Use the Laurent version of this ring on the multiplicative side. In both cases the labelled ring is finite over its invariant ring $R_{\mathbf d}$, since each generator satisfies the monic polynomial of its finite orbit. Here and below the same ring notation on the multiplicative side includes Laurent powers. The word space is therefore a finite module over the Noetherian invariant ring, and evaluation is linear over that ring. In each degree the ideal under consideration is a finite sum of submodules obtained by placing a generating relation between a fixed prefix and suffix and allowing arbitrary decorations of the exterior positions. For a face these submodules are generated over $P_{\mathbf d}$ by the placed face vector, since every inner colour occurs once. For the two-letter kernels one must also keep track of repeated colours.

More precisely, with the exterior words fixed, the labels of a consecutive inner block form fixed intervals within each colour. Let $G$ permute the inner labels of each colour. Write $\Phi_{\rm in}$ (or $\Phi^\times_{\rm in}$) for the partial evaluation
\begin{equation}\label{eq:partial}
 (f_w)_w\longmapsto
 \sum_w\sum_{\sigma\in G}
 \sigma\left(f_w\prod_{\substack{p<q\\p,q\ \mathrm{inner}}}\zeta_{pq}\right)
 \ \in P_{\mathbf d}^G ,
\end{equation}
where $\zeta_{pq}$ uses the colours and variables in positions $p,q$ of $w$. The denominators cancel by alternation. This map is the inner evaluation tensored over the ground field with the identity on the exterior decorations. Its kernel is precisely the inner kernel with arbitrary exterior decorations, since tensoring over a field is exact. In particular the placed quadratic subspaces are $R_{\mathbf d}$-submodules. These descriptions exhaust the two-sided ideal in this degree by expanding the two exterior factors in words.

Choose any closed point of the additive invariant ring, given by a multiset of roots in each colour. In addition to~\eqref{eq:period}, choose $\lambda$ so that
\[
 \exp(-\lambda s)\ne 1
\]
for every nonzero value $s$ at these roots of a same-colour difference or an arrow form $y-x+w_\alpha$. This excludes at most countably many more choices. Thus $x\mapsto e^{\lambda x}$ preserves multiplicities within each colour and identifies the sets of distinct labellings of the two multisets.

Complete at this point and its exponential on the two sides. The completed labelled ring is the product of the power series rings at the distinct labelled tuples above the multiset. Indeed the quotient of the labelled ring by the extended invariant maximal ideal is Artinian, so this ideal and its radical have cofinal powers. The Chinese remainder theorem gives the product. Averaging commutes with completion and identifies the completion of each $P_{\mathbf d}^G$ with the corresponding invariant summand. For each label $l=(i,b)$ on the component at a tuple $\xi$, the substitution
\[
 Z_l=e^{\lambda \xi_l}\exp\big(\lambda(x_l-\xi_l)\big)
\]
has invertible linear term in the local coordinate. It defines a permutation-equivariant isomorphism $D$ from the completed multiplicative ring to the completed additive ring.

Set $h(s)=(1-e^{-\lambda s})/s$ with $h(0)=\lambda$, using its Taylor series at the relevant value. For each pair of positions of colours $i,j$ with roots $x,y$, let
\[
 U_{pq}=\frac{\prod_{\alpha:i\to j}h(y-x+w_\alpha)}
                   {h(y-x)^{[i=j]}} .
\]
Each $U_{pq}$ is a unit by our choice of $\lambda$. For the corresponding multiplicative variables $Z,Z'$ one has $D(\zeta^\times_{ij}(Z,Z'))=U_{pq}\zeta_{ij}(x,y)$ as a fraction. Apply $D$ to a decoration of $w$ and multiply it by $\prod_{p<q}U_{pq}$ in that word. Denote this isomorphism of completed word spaces by $\Theta$. It is semilinear for the isomorphism of completed invariant rings induced by $D$. For any fixed placement let $V$ be the product of factors $U_{pq}$ for pairs not wholly in the inner block. It is independent of the inner order and invariant under $G$, since each exterior position is on the same side of every inner position. Thus
\begin{equation}\label{eq:local}
 \widehat\Phi_{\rm in}\,\Theta=V D\,\widehat\Phi^\times_{\rm in}
\end{equation}
for the partial evaluations~\eqref{eq:partial}. Indeed, after inverting same-colour differences we can apply the identity for each pair inside the sum over $G$, taking $V$ outside the sum by invariance. Even at coincident roots a difference of distinct labelled variables is a nonzero series in each power series ring. The localisation is injective, and both sides of~\eqref{eq:local} are regular, proving equality before localisation. Taking the full block gives $V=1$. Completion over the Noetherian invariant ring is exact on finite modules. Thus the kernel of each completed evaluation is the completion of its kernel. Since $V$ is a unit, $\Theta$ identifies the full kernels and also every placed two-letter kernel, including those in repeated colour.

\subsection{The coefficients after substitution}
Fix a placed face $F$ with vertex set $J$. The forward non-face arrows enter through $\Theta$ and the backward ones through $D(C_a^\times)$. Together they give the common unit
\[
 U_F=\prod_{\substack{\alpha\ \mathrm{within}\ J\\ \alpha\ \mathrm{not\ chosen}}}h(L_\alpha).
\]
The only forward chosen arrow in $v_a$ contributes $h(\ell_a)$. Suppressing the fixed exterior words, the transformed vector is therefore
\begin{equation}\label{eq:transformed}
 \Theta(R_F^\times)=V U_F\sum_a d_a X_a,\qquad
 d_a=D(g_{a-1})h(\ell_a).
\end{equation}
The cyclic prefactors give
\[
 \sum_a d_a\ell_a=D\Big(\sum_a g_{a-1}q_a\Big)
 =D\Big(\sum_a(g_{a-1}-g_a)\Big)=0 .
\]
Lemma~\ref{lem:syzygy} applies on every labelled component. All the swaps it uses involve distinct inner colours, so their arbitrary power series decorations belong to the completed placed quadratic submodules. Hence~\eqref{eq:transformed} is congruent to $V U_F d_k R_F$, a unit multiple of the rational face vector. The labels of the face slots are fixed throughout. As $D$ is onto, this comparison also covers all completed decorations of the placed face.

In the untwisted word space let $\mathcal I$ be the rational evaluation kernel and let $\mathcal J$ be the ideal generated by $\mathcal Q$ and all polynomial decorations of the face vectors $R_F$. Section~\ref{sec:face} gives $\mathcal J\subseteq\mathcal I$. The multiplicative presentation~\eqref{eq:multface} expresses its kernel in this dimension as a finite sum of placed submodules. Completion preserves this sum. By~\eqref{eq:local} the transformed sum equals the completion of $\mathcal I_{\mathbf d}$, and~\eqref{eq:transformed} places it inside the completion of $\mathcal J_{\mathbf d}$. Hence $(\mathcal I/\mathcal J)_{\mathbf d}$ has zero completion at the chosen point. We could choose $\lambda$ separately at every point. A nonzero finite module has nonzero completion at some maximal ideal by Nakayama's lemma. This proves equality in every dimension.

\subsection{Proof of the positive-half theorem}\label{sec:ret}
\begin{proof}[Proof of the presentation in Theorem~\ref{thm:main}]
Restoring the inversion signs of Section~\ref{sec:face} identifies $Y_{\rm face}^+$ with $\mathcal S^\epsilon$. Lemma~\ref{lem:cuts} gives the shorter list~\eqref{eq:one}. The natural map from the positive algebra into the mixed presentation has a left inverse. Send $e_{i,r}$ to itself and all $f_{i,r}$ and $\psi_{i,h}$ to zero. Both sides of each relation in~\eqref{eq:mixed} vanish, as do the reversed pure relations. This argument uses the absence of a prescribed Cartan coefficient.

For the geometric step, the embedding of~\cite[Theorem~1.1]{X} uses the subobject first and the kernel~\eqref{eq:shuffle}. After extension to $K$ its image is $\mathcal W$ by~\cite[Theorem~1.6]{X}. Over the same field~\cite[Lemma~7.1]{X} gives $\mathcal S=\mathcal W$. Twisting both products by~\eqref{eq:twist} preserves the identifications. The geometric comparison is the identity on vertex polynomials, proving the assertion on modes.
\end{proof}
\section{Explicit relations for the five models}\label{sec:examples}

\subsection{Faces with parallel arrows and chords}\label{sec:chords}
Throughout this subsection write an arrow letter $\alpha:i\to j$ for the factor $z_i-z_j+w_\alpha$, and a digit string $[i_1\cdots i_k]$ for $E_{i_1}(z_{i_1})\cdots E_{i_k}(z_{i_k})$ without a sign. These brackets denote currents only in this subsection.

On $\mathbb F_1$ the face $bei$ traverses $1,3,4$. The other internal arrows are $f,g:3\to4$ and $h:4\to1$. All three point backward in $143$. In $314$ only $h$ points backward among the three, and in $431$ only $f,g$ do. Dropping an overall minus sign gives
\[
 \pol\big(fgh[143]+h[314]+fg[431]\big)=0 .
\]
On $\mathrm{dP}_2$ the face $acehi$ traverses $1,2,3,4,5$. Its extra arrows are $b,d,f,g,j,k$. For example, in $15432$ the backward ones are $d,f,g,k$. The relation is
\[
 \pol\big(dfgk[15432]+bfgj[21543]+bdgj[32154]
                 +bdjk[43215]+bdfk[54321]\big)=0.
\]
On $\mathrm{dP}_3$ the six arrows outside the hexagon $abcdef$ are chords. Each one-step rotation reverses the sign, giving
\[
 \pol\begin{aligned}[t]
 \big(&hijk[165432]-ijkl[216543]+gjkl[321654]\\
      &-ghkl[432165]+ghil[543216]-ghij[654321]\big)=0 .
 \end{aligned}
\]
For the triangular face $gik$ on $\mathrm{dP}_3$ there are no additional internal arrows. Up to a common sign the cubic relation reads
\[
 \pol\big([531]+[153]+[315]\big)=0 .
\]
It cannot follow from the quadratic relations together with relations involving all six vertices. The latter generate an ideal supported in dimensions positive at all six vertices. In dimension $\mathbf e_1+\mathbf e_3+\mathbf e_5$, specialise the three roots to $x_3=x_1-w_g$ and $x_5=x_3-w_i$. Then $x_1=x_5-w_k$ by the zero face sum. Every quadratic exchange kills a word in which the exchanged arrow points forward, and imposes no condition on a word with no adjacent forward arrow. All three descending rotations have this latter property. Their sum survives the specialised quadratic quotient.

\subsection{The shorter currents for the plane and square}

For $\mathbb P^2$ let the weights in each successive row of parallel arrows be $(u,v,-u-v)$. On the square take $(u,-u)$ and $(v,-v)$ alternately, starting at vertex one. Here $u,v$ are independent torus parameters. In each model differences of parallel edges give cycles whose weights span $\mathbb Q u+\mathbb Q v$, so the two periods are rationally independent. For these actions there is a shorter equivalent choice of relations, proposed as cyclic expressions in~\cite[Appendix~D, (D.1)--(D.2)]{GLY}. The four indexed pairs in (D.1) for the square are $(a,b),(c,d),(f,e),(h,g)$ in our labels. We use the projection of Section~\ref{sec:main}.

\begin{cor}\label{cor:short}
For these weights one may replace all the face relations by the corresponding single family below, retaining~\eqref{eq:quadratic}. Write $E_j=E_j(z_j)$ and let $\operatorname{Cyc}$ sum all $n$ simultaneous rotations $j\mapsto j+a\bmod n$ of vertex and variable indices, for $0\le a<n$, without signs.
\begin{align}
 \pol\operatorname{Cyc}\big[(z_1-2z_2+z_3)E_3 E_2 E_1\big]&=0
       &&(\mathbb P^2),\label{eq:tri}\\
 \pol\operatorname{Cyc}\big[(z_1-z_2-z_3+z_4)E_4 E_3 E_2 E_1\big]&=0
       &&(\mathbb F_0).\label{eq:sq}
\end{align}
\end{cor}

\begin{proof}
Use one root $x_i$ at each vertex, with all vertex indices in $\{1,\ldots,n\}$ read cyclically. Put $X_i=x_{i+1}-x_i$ and denote these differences in order by $X,Y,Z$ or $X,Y,Z,U$. Let $p_i=A_{i,i+1}(X_i)$ and let $V_i=[i, i-1,\ldots,i+1]$ be a decorated word with unit decoration in the notation of Section~\ref{sec:face}. Its only forward side is $i\to i+1$, so its value is $p_i$. The same two-chain exchange as in Lemma~\ref{lem:cuts}, with entire sides in place of single arrows, yields
\[
 p_j V_i=p_i V_j\pmod{\mathcal Q}.
\]
Indeed each intermediate value is a subproduct of $p_i p_j$. The untwisted decoration vector on these words for the cyclic expression, up to an overall sign, is
\[
 (c_i)_i=
 \begin{cases}
 (Y-Z,\ Z-X,\ X-Y)&(\mathbb P^2),\\
 (U-Y,\ Z-X,\ Y-U,\ X-Z)&(\mathbb F_0).
 \end{cases}
\]
This follows by substituting $z_i=-x_i$ and using the sign $(-1)^{n-1}$ of a one-step rotation. On the plane $p_i=P(X_i)$ with $P(t)=(t+u)(t+v)(t-u-v)$. The constant and linear terms cancel in $\sum_i c_i p_i$ and the cubic contribution is $(X-Y)(X-Z)(Y-Z)(X+Y+Z)=0$. On the square $p_i=X_i^2-u^2$ for odd $i$ and $X_i^2-v^2$ for even $i$. The sum is $(X-Z)(U-Y)(X+Y+Z+U)=0$. Thus the shorter relations hold in the shuffle.

For the converse, call $(b_i)_{i=1}^n$ a syzygy if $\sum_i b_i p_i=0$ in $K[x_1,\ldots,x_n]$. We claim that every syzygy is a combination of $(c_i)_i$ and the pairs with entries $p_j,-p_i$ at $i,j$. Localise at a maximal ideal. If some $p_i$ is a unit the pairs suffice. If all $p_i$ vanish in the residue field, some $c_i$ must be a unit. Otherwise the three plane differences would coincide and be zero, contradicting $P(0)\ne0$. On the square $X=Z=-Y=-U$ would imply $u^2=v^2$. For a unit $c_i$, subtract $(b_i/c_i)(c_j)_j$ from $(b_j)_j$ to eliminate its $i$th entry. The remaining $p_j$ are monic polynomials in distinct independent coordinates since deleting one side leaves a path. Each stays monic in its own variable after quotienting by the preceding ones. Thus the sequence is regular, also after localisation at the chosen common zero. Exactness of the Koszul complex gives generation of its first syzygies by pairs. This proves the claim at all maximal ideals and hence globally.

Every face passes through all vertices in cyclic order, so its descending rotations are precisely the $V_i$. By~\eqref{eq:payment} its decoration vector is a syzygy on the $p_i$. The pair syzygies already hold modulo $\mathcal Q$, and varying the polar indices gives all polynomial multiples of the cyclic vector. This proves the converse by Theorem~\ref{thm:main}.
\end{proof}

\paragraph{Why the projection matters.}
In the plane, take the coefficient of $z_1^0z_2^{-1}z_3^{-1}$ in the cyclic expression \emph{before} projection in~\eqref{eq:tri}. Only the terms linear in $z_1$ contribute, with all three modes zero. The descending words have odd inversion number and their evaluations before twisting are $P(Z),P(X),P(Y)$ in order of rotation. Hence the signed shuffle value is
\[
 -P(Z)-P(X)+2P(Y).
\]
At $X=Y=1$ and $Z=-2$ this is $9-3(u^2+uv+v^2)\ne0$. The full Laurent series would therefore impose a false relation. The projected identity discards exactly such boundary coefficients.
\section{Specialisation and bases of the positive half}\label{sec:bases}

Via the presentation in Theorem~\ref{thm:main}, write $\mathsf Y=Y_{\rm face}^+=\mathcal W^\epsilon$ in this section. Two filtrations answer different questions. The sum of mode indices gives normal forms in the generators. Polynomial degree in the Chern roots gives a degeneration to the full nonequivariant Hall algebra. An example at the end of the section distinguishes them.

\subsection{Normal words in the modes}

In each dimension vector order words first by the sum of their mode indices and then lexicographically by their sequences of pairs $(i,r)$, with the colour compared first. Call a word normal if its signed shuffle polynomial does not lie in the $K$-span of the preceding shuffle polynomials. Include the empty word. For $m\ge0$ let $D_{\mathbf d,m}$ be the matrix whose columns are the signed shuffle polynomials of words of dimension $\mathbf d$ and index sum at most $m$, in the monomial basis of $P_{\mathbf d}$. Keep only the finitely many rows that occur, and set $\operatorname{rank}D_{\mathbf d,-1}=0$.

\begin{prop}\label{prop:normal}
Normal words form a basis. Replacing a nonnormal contiguous subword by its expansion in earlier normal words gives a terminating reduction with unique normal form. The number of basis words of index sum $m$ is
\[
 \operatorname{rank}_K D_{\mathbf d,m}-\operatorname{rank}_K D_{\mathbf d,m-1}.
\]
\end{prop}
\begin{proof}
Every word has finitely many predecessors in its dimension. Compute each column by the signed evaluation of Section~\ref{sec:face}, clearing the same-colour Vandermondes before summation and dividing them out afterwards. Column elimination gives the stated counts, and the presentation identifies the column space with the indicated span in $\mathsf Y$. Concatenating a common prefix and suffix preserves strict order between two words in the same dimension. Consequently every replacement decreases the word, and any word containing a nonnormal factor is nonnormal. There are only finitely many smaller words and every expansion is finite, so reduction terminates. Two reduced expansions have the same shuffle and hence coincide by independence.
\end{proof}

\subsection{The integral form and its fibres}\label{sec:lattice}

Let $R_{\mathbf d,A}$ be the ring of separately symmetric root polynomials with coefficients in $A$. Set
\[
 \mathcal Y_{\mathbf d}=\mathsf Y_{\mathbf d}\cap R_{\mathbf d,A},
 \qquad \mathcal Y=\bigoplus_{\mathbf d}\mathcal Y_{\mathbf d},
\]
with the signed shuffle product. Let $\mathcal V$ be its $A$-subalgebra generated by the $(-x_{i,1})^r$ in dimensions $\mathbf e_i$. By an integral form we mean an $A$-algebra, free as an $A$-module, whose extension to $K$ gives $\mathsf Y$.

\begin{prop}\label{prop:saturation}
The Hall embedding identifies $\mathcal H_T^\epsilon$ with the integral form $\mathcal Y$. In particular
\[
 \mathcal Y=\left\{f\in\bigoplus_{\mathbf d}R_{\mathbf d,A}:
      af\in\mathcal V\ \text{for some }0\ne a\in A\right\}.
\]
Let $Y_{A}^{\rm pres}$ denote the presentation~\eqref{eq:quadratic}, \eqref{eq:one} over $A$. Its quotient by $A$-torsion is $\mathcal V$. For every ring homomorphism $A\to k$ to a field, the map $\mathcal Y\otimes_A k\to\bigoplus_{\mathbf d}(R_{\mathbf d,A}\otimes_A k)$ is injective. The image of $Y_A^{\rm pres}\otimes_A k$ in that fibre is exactly the vertex-generated subalgebra.
\end{prop}
\begin{proof}
Write $J_A$ for the signed Hall image over $A$. Its source and its cokernel in the polynomial ring are free over $A$ by~\cite[Theorem~1.1]{X}. Hence $J_A$ is saturated and remains embedded after base change. Localising identifies $J_A\otimes_A K$ and $\mathcal V\otimes_A K$ with $\mathsf Y$. Intersecting with the polynomial ring gives the formula. Evaluation on the integral presentation surjects onto $\mathcal V$ by the polynomial identities of Section~\ref{sec:face}. Its kernel vanishes after localisation, and its target is torsion-free. This proves the torsion assertion. After base change every element in the image is still a linear combination of products of the specialised vertex classes, and all such products occur.
\end{proof}

For the surface in the chosen row, take $\Delta$ as in~\eqref{eq:det}. By Theorem~\ref{thm:surface}, the last image in Proposition~\ref{prop:saturation} equals the full fibre exactly when $\Delta$ has nonzero image in $k$. Thus taking the integral form and specialising its generators are distinct operations. For the plane the difference is already measured by the quotient in Section~\ref{sec:raising}.

\begin{prop}\label{prop:torsion}
For the plane with $A=\mathbb Q[u,v]$ and parallel weights $(u,v,-u-v)$ as in Section~\ref{sec:examples}, take the coefficient of $z_1^{-1}z_2^{-1}z_3^{-1}$ in the cyclic sum in~\eqref{eq:tri}. Its class in $Y_A^{\rm pres}$ is nonzero torsion. At $u=v=0$ this class remains nonzero in the specialised presentation but maps to zero in the vertex-generated shuffle.
\end{prop}
\begin{proof}
The cyclic sum vanishes in the shuffle by the polynomial identity in the proof of Corollary~\ref{cor:short}, valid before localising. Thus it suffices by Proposition~\ref{prop:saturation} to detect the class after setting $u=v=0$.

Use the untwisted decorated words of Section~\ref{sec:face} in dimension $(1,1,1)$, and retain the coefficient of $V_1=[132]$ modulo $(X,Y)^2$, where $X=x_2-x_1$, $Y=x_3-x_2$ and $Z=-X-Y$. The two adjacent pairs in $V_1$ reverse the sides $3\to1$ and $2\to3$. A quadratic exchange contributing to that coordinate therefore carries $Z^3$ or $Y^3$. In a face coefficient the two backward sides each leave two unchosen arrows, giving $Z^2Y^2$. Polynomial decorations preserve these vanishings and no other placement is possible in this dimension. The cyclic sum, however, has coefficient $\pm(Y-Z)=\pm(X+2Y)$, which survives. This proves both assertions.
\end{proof}

\subsection{The filtration by root degree}\label{sec:filtration}

Let $F_m\mathsf Y_{\mathbf d}$ consist of polynomials of total root degree at most $m$, with $K$ in degree zero. Take $F_m=0$ for $m<0$. Define the Euler form of the full quiver by
\[
 \chi(\mathbf a,\mathbf b)=\sum_i a_i b_i-
                 \sum_{\alpha:i\to j}a_i b_j.
\]
In~\eqref{eq:shuffle} the degree of the cross factors is at most $-\chi(\mathbf a,\mathbf b)$. Hence
\[
 F_m\mathsf Y_{\mathbf a}\,F_n\mathsf Y_{\mathbf b}
 \subseteq F_{m+n-\chi(\mathbf a,\mathbf b)}\mathsf Y_{\mathbf a+\mathbf b}.
\]
Use this target index for multiplication on $\operatorname{gr}_F \mathsf Y=\bigoplus_{\mathbf d,m} F_m\mathsf Y_{\mathbf d}/F_{m-1}\mathsf Y_{\mathbf d}$. Lowering one input index lowers the target index, and bilinearity of $\chi$ makes the shifts associative. Write $\mathcal H_0$ for the Hall algebra with the trivial acting torus, graded in each dimension by homogeneous root degree in its polynomial realisation.

\begin{prop}\label{prop:gr}
Taking the homogeneous part of root degree $m$ on the $m$th quotient induces an isomorphism, with the preceding multiplication convention,
\[
 \operatorname{gr}_F \mathsf Y \ \simeq\ (\mathcal H_0\otimes_{\mathbb Q}K)^\epsilon .
\]
\end{prop}
\begin{proof}
Give the roots and the degree-two generators of $A$ degree one. The Hall image is homogeneous for this total degree by~\cite[(1.5), (1.8) and \S2]{X}. Let $A_+$ denote the positive-degree ideal of $A$. Reduction modulo $A_+$ identifies $\mathcal Y/A_+\mathcal Y$ with the nonequivariant signed Hall image by Proposition~\ref{prop:saturation} and the comparison with the fibre in~\cite[\S2]{X}.

In each dimension choose a homogeneous rational basis of that image and lift it homogeneously to $\mathcal Y$. The lifts span over $A$. Indeed after subtracting lifts of the reduction, the remainder is a sum of positive-degree parameters times elements of smaller total degree. Induct on degree. The top root parts of the lifts are the original basis elements. In each degree they remain independent over $K$ by extension of scalars. Considering the largest root degree in a finite combination now gives a filtered basis over $K$.

For the product of two symbols, take the part of the target degree above. Clearing the common same-colour differences reduces the computation to polynomials. Only the terms with all $w_\alpha$ dropped from the cross factors can contribute. Dividing out the common differences gives the zero-weight shuffle, including the same sign.
\end{proof}

\subsection{A Poincar\'e--Birkhoff--Witt basis}\label{sec:pbw}

We use the theorem of Davison and Meinhardt for the nonequivariant critical Hall algebra to obtain a Poincar\'e--Birkhoff--Witt (PBW) basis of the positive half. The basis depends on choices. It consists of products of symmetrised blocks.

Choose real $\omega_i$ linearly independent over $\mathbb Q$. For a nonzero dimension vector $\mathbf d$ set
\[
 \mu(\mathbf d)=\frac{\sum_i\omega_i d_i}{|\mathbf d|},
 \qquad p(\mathbf d)=\chi(\mathbf d,\mathbf d)\pmod 2.
\]
The parity $p$ here is the virtual cohomological parity used in Hall symmetrisation. The parity of a word of raising modes remains $|\mathbf d|\bmod 2$.

\begin{cor}\label{cor:pbw}
There exists a collection of homogeneous letters in $\mathcal H_0$, each of nonzero dimension and with a specified root degree, with the following property. Choose lifts in $\mathsf Y$ of their symbols under Proposition~\ref{prop:gr}. Form finite multisets of these lifts, allowing no repetition of a letter with $p=1$. Group by slope, take the signed average of products within each group, and multiply the groups in strictly decreasing slope. For the average choose a reference order and give a permutation the sign it induces on the odd letters. The resulting elements, including the empty product, form a filtered $K$-basis of $\mathsf Y$. For dimensions $\mathbf d_a$ and root degrees $m_a$ listed in block order, the filtration degree is
\[
 \sum_a m_a-\sum_{a<b}\chi(\mathbf d_a,\mathbf d_b).
\]
\end{cor}
\begin{proof}
Use all representations and the central charge $Z(\mathbf d)=-\sum_i\omega_i d_i+\sqrt{-1}|\mathbf d|$. Equal slopes imply proportional dimension vectors, so the skew Euler form vanishes on each slope. This gives genericity in~\cite[Definition~3.1]{DM}. In the order of Table~\ref{tab:faces} the arrow sets $ghi,gh,hij,gij,fkl$ each meet every face of their row once. Scaling those arrows gives the trace potential weight one, so Euler's identity gives zero as the only possible critical value. This auxiliary scaling is used only to check the critical value condition.

Use the untwisted Hall multiplication and the corresponding symmetry in~\cite[Theorem~D and Corollary~6.13]{DM}. The order of the factors puts the subobject first~\cite[(38)]{DM}. After forgetting the Hodge structures, a homogeneous basis of the embedded spaces in that corollary supplies the letters. In root degree $m$ the virtual degree is $2m+\chi(\mathbf d,\mathbf d)$, and the ordered product shift in virtual degree is $\chi(\mathbf b,\mathbf a)-\chi(\mathbf a,\mathbf b)$, as in~\cite[proof of Lemma~9.3]{X}. This gives exactly the shift of Section~\ref{sec:filtration}.

For two letters in the same block, write their dimensions as $u\mathbf v,v\mathbf v$ with $\mathbf v$ primitive. With $r=\chi(\mathbf v,\mathbf v)$ the extra sign exponent in~\cite[(15)]{DM} is $uv(r+r^2)$, which is even. Hence the usual signs for virtual parity give the symmetrisation in the cited corollary. Also $\epsilon(u\mathbf v,v\mathbf v)=\epsilon(v\mathbf v,u\mathbf v)$. Twisting therefore multiplies each entire basis element by a common sign. The nonequivariant theorem thus gives a basis of the associated graded algebra. The products of the lifts have these elements as their symbols, so independence follows in highest degree and spanning follows by induction on degree.
\end{proof}

\subsection{A finite formula for the character}\label{sec:hilb}

The filtered character in dimension $\mathbf d$ is
\[
 h_{\mathbf d}(t)=\sum_{m\ge0}\dim_K(F_m\mathsf Y_{\mathbf d}/F_{m-1}\mathsf Y_{\mathbf d})\,t^m .
\]
It can be computed without finding the letters of Corollary~\ref{cor:pbw}. Write $c_{i,j}$ for the $j$th elementary symmetric function of the roots of colour $i$, of weight $j$ for $1\le j\le d_i$. In $R_{\mathbf d}=K[c_{i,j}]$ choose a monomial order comparing weighted degree first. For an ideal $\mathfrak a$ let $\operatorname{in}(\mathfrak a)$ be the monomial ideal generated by the leading monomials of its nonzero elements. Let $\mathcal G_{\mathbf d}$ be the finite minimal monomial generating set of $\operatorname{in}(\mathcal W_{\mathbf d})$.

\begin{prop}\label{prop:character}
In every dimension vector one has
\[
 h_{\mathbf d}(t)=
 \frac{\displaystyle\sum_{\varnothing\ne B\subseteq \mathcal G_{\mathbf d}}
           (-1)^{|B|+1}\,t^{\deg\operatorname{lcm}(B)}}
      {\displaystyle\prod_{i\in I}\prod_{j=1}^{d_i}(1-t^j)} .
\]
Here the least common multiple uses the maximum exponent of each variable and $\deg$ uses the weights above. The series is independent of the chosen order and of the weights satisfying the hypotheses of Theorem~\ref{thm:main}.
\end{prop}
\begin{proof}
The face-vanishing space $\mathcal W_{\mathbf d}$ is an ideal for ordinary multiplication. For each face whose colours occur, choose the first root in each colour and impose the affine edge equations. Intersect the kernels of the resulting substitutions on $R_{\mathbf d}$. Symmetry gives all other choices. Each kernel is computed by eliminating the roots from the edge equations and the equations identifying the $c_{i,j}$ with the elementary symmetric polynomials. If no face occurs the ideal is the entire ring. A Gr\"obner basis of the intersection gives $\mathcal G_{\mathbf d}$.

Choose a monic element with leading monomial $g$ for each $g\in \mathcal G_{\mathbf d}$. For each monomial $M$ divisible by such a $g$, select one divisor and multiply its element by $M/g$. These polynomials have distinct leading monomials, and cancelling the leading term of any element of the ideal gives a descending induction proving spanning. Since the order compares degree first, the basis respects the filtration. Counting the union of the sets of multiples by inclusion and exclusion proves the formula. Proposition~\ref{prop:gr} gives independence of the weights.
\end{proof}

For a finite conversion to modes, take all words of dimension $\mathbf d$ with each index at colour $i$ less than $d_i$. Their shuffles generate $\mathcal W_{\mathbf d}$ over $R_{\mathbf d}$. Indeed every labelled root satisfies the monic polynomial of degree $d_i$ with the roots of its colour, and evaluation is $R_{\mathbf d}$-linear. Reduce the decorations of an arbitrary word by these polynomials and use Theorem~\ref{thm:main}. Tracking polynomial combinations in a Gr\"obner basis computation on these finitely many shuffles expresses each filtered basis element in their span. Expanding each symmetric multiplier in labelled slots then gives a finite combination of modes.

\paragraph{The plane and the square.}
Use the independent $u,v$ of Section~\ref{sec:examples} and take one root at every vertex. In both cases parallel arrows have pairwise distinct weights. Keep $x_1$ as a free translation coordinate and use successive differences $X,Y,Z$ on the plane and $X,Y,Z,U$ on the square, with sum zero in each case. For the plane put $P(s)=(s+u)(s+v)(s-u-v)$. The six face lines correspond to the six ordered pairs of distinct roots of $P$ in the $(X,Y)$-plane. Their ideal is
\[
 \left(P(X),\frac{P(Y)-P(X)}{Y-X}\right).
\]
Indeed these two polynomials vanish there. Division by the second, monic of degree two in $Y$, and then by the first leaves the six monomials $X^aY^b$ with $0\le a<3$, $0\le b<2$. Since there are six distinct points, these span a quotient of dimension exactly six and the ideal is the full vanishing ideal. Division does not increase degree. For the square the four lines have ideal $(X+Z,X^2-u^2,Y^2-v^2)$ with transverse basis $1,X,Y,XY$. Subtracting the quotient series from the ambient series gives
\[
 h_{(1,1,1)}(t)=\frac{t^2+t^3-t^5}{(1-t)^3},\qquad
 h_{(1,1,1,1)}(t)=\frac{1-(1-t)(1-t^2)^2}{(1-t)^4}.
\]
On the plane the divided difference has root degree two. Every single mode word of that dimension has root degree at least three, since some full bundle of three parallel arrows points forward. Thus the root filtration detects cancellations between words that a list of their individual degrees would miss.
\section{Paths, columns and complementary chains}\label{sec:paths}

Two properties of the path order control the relations on the crystal. Atoms with the same colour and spectral coordinate form a chain. The interval traced by a complement of an arrow is the union of two chains with disjoint interiors. The first property controls the poles in the transition coefficients. The second will exclude a nonzero matrix entry of a face relation.

\subsection{The degree of a path}

For the path degrees introduced in Section~\ref{sec:main}, take the following charges $\rho_\alpha$ in alphabetical arrow order, from~\cite[\S7.1, p.~30]{X}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Surface & Charges $\rho_\alpha$\\
\midrule
$\mathbb P^2$ & $2/3$ on each arrow\\
$\mathbb F_0$ & $1/2$ on each arrow\\
$\mathbb F_1$ & $(2,4,3,3,5,4,5,3,3,4)/6$\\
$\mathrm{dP}_2$ & $(2,4,2,4,2,2,2,2,2,4,4)/5$\\
$\mathrm{dP}_3$ & $(1,1,1,1,1,1,2,2,2,2,2,2)/3$\\
\bottomrule
\end{tabular}
\end{center}
Direct summation using Table~\ref{tab:faces} gives, for every arrow $\alpha$, face $F$ and vertex $i$,
\[
 0<\rho_\alpha<1,\qquad
 \sum_{\alpha\in F}\rho_\alpha=2,\qquad
 \sum_{\alpha\text{ incident to }i}(1-\rho_\alpha)=2.
\]
Thus the charges satisfy the consistency conditions of~\cite[Definition~7.1]{B}. Recall the normalisation
\[
 d_\alpha=\rho_\alpha/2,\qquad d(p)=\sum_{\alpha\in p}d_\alpha
\]
with multiplicities. Each face loop has degree one, so both complements of $\alpha$ have degree $1-d_\alpha$. In particular $d([p])=d(p)$ is well defined. A strict extension increases degree. A bound on degree bounds the number of arrows by positivity of $\min_\alpha d_\alpha$, so every atom has a finite lower set. An addable atom other than the trivial path is a one-arrow extension of some atom in the ideal. This proves finiteness of the sums in~\eqref{eq:raise}.

We spell out how the two consistency results used below apply to these quivers. The directed face polygons form a cellulation of the torus. Each arrow lies on two faces of opposite signs. Joining the centres of the two faces across their common arrow gives a dual graph, bipartite by the signs. Its polygonal tiles correspond to quiver vertices. For the convexity hypothesis of~\cite[\S2]{D}, replace each arrow by a rhombus with sides of length one, whose opposite corners are the two endpoints of the arrow and whose other two corners are the incident face centres. Give it angles $\pi\rho_\alpha$ at the centres and $\pi(1-\rho_\alpha)$ at the endpoints. Glue the rhombi along the corresponding vertex--centre sides. The two consistency sums give angle $2\pi$ at every corner of the glued surface. The resulting flat torus has Euclidean universal cover. The diagonals joining face centres bound the lifted dual tiles, and the interior angle between consecutive sides associated to $\alpha,\beta$ is $\pi(\rho_\alpha+\rho_\beta)/2<\pi$. Thus these tiles are convex. Choosing the clockwise faces as black recovers the given arrow directions in the dual quiver of~\cite[\S2]{D}.

By~\cite[Theorem~7.6]{B} the path algebra with the F-term relations has cancellation. This gives cancellation for path classes, since the two-sided ideal of the binomial relations is the linear span of differences of paths related by moves. In particular one may cancel a common prefix or suffix. Denote by $\omega_i$ the class of a face loop based at $i$. Adjacent faces give the same loop class at $i$ by a single F-term move. Passing around $i$ proves independence of the face. For any arrow $\alpha:i\to j$ the two rotations of a face through $\alpha$ give $\omega_i\alpha=\alpha\omega_j$ in traversal order. Cancelling a common power of $\omega_i$ is precisely the implication from weak equivalence to F-term equivalence required in~\cite[Definition~2.5]{D}.

\subsection{Lifts and spectral coordinates}

Choose a lift $\widetilde o$ of the origin in the universal cover. Each path from $o$ lifts uniquely from $\widetilde o$. An F-term move preserves the lifted endpoint because both complements are homotopic, relative to their endpoints, to the same backwards arrow. For each lifted vertex $v$ of colour $i$ define its \emph{column} by
\[
 \mathcal C(v)=\{[p]\in\mathcal C_o:\text{the lift of }p\text{ ends at }v\}.
\]
Throughout, concatenation of path classes is written in traversal order, as for paths.

\begin{lem}\label{lem:columns}
For every lifted vertex $v$ of colour $i$, the degrees of the atoms in $\mathcal C(v)$ are
$r_v+n$ for $n\in\mathbb N$, where $r_v$ is the smallest degree. There is exactly one atom $p_{v,n}$ at each \emph{level} $n$, of degree $r_v+n$, and $p_{v,n+1}=p_{v,n}\omega_i$. All have the same spectral coordinate $t_v$. Among lifts of a fixed colour this coordinate determines $v$.
\end{lem}

\begin{proof}
Replace each backwards arrow in a walk from $\widetilde o$ to $v$ by a complementary path. This gives a directed path, so the column is nonempty. Its degrees have a minimum by finiteness below each degree bound.

Paths to the same lifted endpoint are homotopic relative to the endpoints on the torus. For such paths the degrees differ by an integer, and the paths are F-term equivalent if their degrees agree~\cite[Lemma~8.4 and its proof]{B}. To see the integer assertion directly, invert the face loops. An arrow $\alpha:i\to j$ then has inverse $P\omega_i^{-1}$ for either complement $P$. An elementary deformation across a face inserts or removes one face loop, up to transport along the path by $\omega_i\alpha=\alpha\omega_j$. Backtracking has degree zero. These moves generate homotopy of edge paths, and a face loop contributes one to the degree. If the net exponent is zero, clearing a common loop power and cancelling it gives equality of the original path classes. This argument works for any starting lift. Now append successive powers of $\omega_i$ to a least-degree path at $v$. This yields all classes at $v$, in increasing order, as in~\cite[Lemmas~2.8--2.9]{D}.

The spectral coordinate is constant on this chain by the zero face sums. Two distinct lifts of the same colour differ by a nonzero deck translation. The projections of paths to those lifts, one followed by the reverse of the other, therefore give a nontrivial class in the fundamental group of the torus and hence in its integral first homology. The difference of their coordinates is the value of the weight cocycle on this class. It is nonzero by rational independence of the periods.
\end{proof}

Write $\alpha$ also for a lift of an arrow. If this lift runs from $u$ to $v$, then for each $n\in\mathbb N$ Lemma~\ref{lem:columns} gives
\begin{equation}\label{eq:steps}
 h_\alpha=r_u+d_\alpha-r_v,\qquad
 p_{u,n}\alpha=p_{v,n+h_\alpha}.
\end{equation}
The shift $h_\alpha$ belongs to the lift and may vary between lifts of the same arrow. A complementary path from $v$ to $u$ shifts the level by $1-h_\alpha$. Both shifts are nonnegative integers, so $h_\alpha\in\{0,1\}$. For $J\in\mathcal J_o$ put
\begin{equation}\label{eq:match}
 n_v(J)=|J\cap\mathcal C(v)|,\qquad
 H_\alpha(J)=h_\alpha+n_u(J)-n_v(J).
\end{equation}
The occupied levels in a column are $0,\ldots,n_v(J)-1$.

\begin{lem}\label{lem:matching}
A finitely supported family $(n_v)_v$ of nonnegative integers specifies the first $n_v$ atoms of each column. With $H_\alpha=h_\alpha+n_u-n_v$ for $\alpha:u\to v$, their union is a lower ideal exactly when $0\le H_\alpha\le1$ on every lifted arrow. For an ideal, exactly one arrow on each lifted face has $H_\alpha=1$.
\end{lem}

\begin{proof}
For the set consisting of the first $n_v$ atoms at each $v$, closure under predecessors along $\alpha:u\to v$ requires that $m+h_\alpha<n_v$ imply $m<n_u$ for all $m\ge0$. This is equivalent to $n_v\le n_u+h_\alpha$.
Closure under the complementary path means $n_u\le n_v+1-h_\alpha$.
These are necessary, and closure under single-arrow predecessors alone suffices. On a lifted face the differences in~\eqref{eq:steps} and~\eqref{eq:match} telescope, giving $\sum_{\alpha\in F}H_\alpha=1$.
\end{proof}

\begin{lem}\label{lem:resonance}
Distinct atoms of the same colour and coordinate are comparable. If $\alpha:i_a\to i_b$ and $t_b=t_a+w_\alpha$, then $a$ and $b$ are comparable. Distinct parallel arrows have distinct weights.
\end{lem}

\begin{proof}
The first assertion follows from Lemma~\ref{lem:columns}. For the second, lift $\alpha:u\to v$ from the column of $a$. Then $a=p_{u,n}$ and $b=p_{v,m}$ for some $n,m$, since $a\alpha$ and $b$ have the same colour and coordinate. If $m\ge n+h_\alpha$, then $a\le a\alpha\le b$. Otherwise $m+1-h_\alpha\le n$, so for a complement $P$ we have $b\le bP\le a$ by~\eqref{eq:steps}.

Two parallel arrows of equal weight, lifted from the same point, would have the same lifted endpoint by period independence. Their degrees would differ by an integer. Both are in $(0,1)$, so the arrows would be F-term equivalent. Since both sides of each F-term move have length at least two, a single arrow admits no move.
\end{proof}

\subsection{The interval of a complementary path}

A cover $a<b$ means that no atom lies strictly between $a$ and $b$. We call a chain between two fixed endpoints saturated if every consecutive pair is a cover. Covers are exactly extensions by single arrows. Indeed such an extension cannot be factored into two strict extensions, by cancellation and the absence of moves on one arrow. Longer paths give intermediate atoms.

\begin{lem}\label{lem:interval}
Let $P,P'$ be the two complements of an arrow and let $q=pP=pP'$ for an atom $p$ of the required colour. The interval
$[p,q]=\{a:p\le a\le q\}$
consists of the two saturated chains traced by $P$ and $P'$. Their only common atoms are $p,q$.
\end{lem}

\begin{proof}
In Table~\ref{tab:faces} no ordered pair of consecutive arrows occurs twice in the cyclic face words, including the wrap from the last arrow to the first. Indeed the numbers of distinct pairs are $18,16,20,22,24$ in table order, twice the respective arrow counts. Every complement has length at least two. If it occurred as a proper subpath of $P$, its first two arrows would identify its face with the face containing $P$. All complements of that face have the same length as $P$, a contradiction. Hence the only possible move on $P$ replaces the whole path by $P'$, and the same argument applies to $P'$.

Each cover has a unique arrow label by cancellation and the absence of moves on single arrows. Thus reading the covers of a saturated chain from $p$ to $q$ and cancelling $p$ yields a representative of $P$. There are only the two above. Their first arrows differ, as do their last arrows, by uniqueness of the consecutive pairs containing the omitted arrow. A shared interior atom would permit switching from one chain to the other there, giving a third representative. Every atom of the finite interval lies on a saturated chain, which proves the claim.
\end{proof}

For example, take $\mathrm{dP}_3$ with origin $2$ and write $p$ for the atom of the trivial path. The faces $abcdef$ and $ahdk$ give the two complements of $a$ in Figure~\ref{fig:interval}. In this example brackets denote path classes and $q=[bcdef]=[hdk]$. The two paths have lengths five and three but both have degree $5/6$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[qvertex] (v0) at (-5.86,0) {2};
 \qv{3}{-3.42}{1.23}\qv{4}{-1.14}{1.23}\qv{5}{1.14}{1.23}\qv{6}{3.42}{1.23}
 \qv{1}{5.86}{0}
 \node[qvertex] (w4) at (-1.14,-1.23) {4};
 \node[qvertex] (w5) at (1.14,-1.23) {5};
 \draw[qstrong] (v0)--node[qmark] {$b$}(v3);
 \draw[qstrong] (v3)--node[qmark] {$c$}(v4);
 \draw[qstrong] (v4)--node[qmark] {$d$}(v5);
 \draw[qstrong] (v5)--node[qmark] {$e$}(v6);
 \draw[qstrong] (v6)--node[qmark] {$f$}(v1);
 \draw[qedge] (v0)--node[qmark] {$h$}(w4);
 \draw[qedge] (w4)--node[qmark] {$d$}(w5);
 \draw[qedge] (w5)--node[qmark] {$k$}(v1);
 \node[above=3pt,font=\small] at (v3.north) {$[b]$};
 \node[above=3pt,font=\small] at (v4.north) {$[bc]$};
 \node[above=3pt,font=\small] at (v5.north) {$[bcd]$};
 \node[above=3pt,font=\small] at (v6.north) {$[bcde]$};
 \node[below=3pt,font=\small] at (w4.south) {$[h]$};
 \node[below=3pt,font=\small] at (w5.south) {$[hd]$};
 \node[below=3pt,font=\small] at (v0.south) {$p$};
 \node[below=3pt,font=\small] at (v1.south) {$q$};
\end{tikzpicture}
\caption{The two complementary paths at arrow $a$ on $\mathrm{dP}_3$, starting at colour $2$.
Each circle is a path class, numbered by its colour. The two occurrences of colour $4$ represent different atoms, as do the two of colour $5$. Both chains end at $q=[bcdef]=[hdk]$.}\label{fig:interval}
\end{figure}

The ideal consisting of $p$ and the four interior atoms of the upper chain admits $[h]$ as its next atom. It cannot yet contain $q$, since $[hd]$ must precede $q$. This distinction will enter both the operator kernel and the vacuum calculation.
\subsection{Minimality of the face coefficients}\label{sec:minimal}

We now use the path description to distinguish relations, even when several faces visit exactly the same vertices. Recall the decorated words of Section~\ref{sec:face}. For $F\in\mathcal F$ let $D_F$ be its vertex set and $\mathbf d_F=\sum_{i\in D_F}\mathbf e_i$. In this dimension the labels are unique. In $K[x_i:i\in D_F]$ put
\[
 I(F)=(L_\alpha:\alpha\in F),\qquad
 \lambda_F:K[x_i:i\in D_F]\longrightarrow K[t],
 \qquad x_{i_1}\longmapsto -t,\quad L_\alpha\longmapsto 0\quad(\alpha\in F).
\]
Indeed the equations determine the remaining variables successively. The face sum closes the cycle, and $\ker\lambda_F=I(F)$.

\begin{lem}\label{lem:line}
If $\beta:i\to j$ has both ends in $D_F$ and does not belong to $F$, then $\lambda_F(L_\beta)\in K^\times$.
\end{lem}
\begin{proof}
Let $p$ be the directed segment of $F$ from $i$ to $j$. The value in question is the weight of $\beta$ minus the weight of $p$. If it were zero, the two paths starting at $i$ would have the same lifted endpoint by Lemma~\ref{lem:columns} with origin $i$. Both degrees lie strictly between zero and one, since $p$ is a proper segment. Their difference is an integer, so the paths represent the same atom. No F-term move applies to a single arrow. This forces $p=\beta$, contrary to the choice of $\beta$.
\end{proof}

\begin{proof}[Proof of the minimality assertion in Theorem~\ref{thm:main}]
In dimension $\mathbf d_F$, extract the coefficient of the rotation $v_1$ of $F$ from an untwisted decorated word sum $u$. Define
\[
 \mathcal L_F(u)=
 \frac{\lambda_F(\operatorname{coeff}_{[v_1]}u)}
      {\lambda_F(C_1(-x))}.
\]
Here $C_1$ is the polynomial in the current variables from~\eqref{eq:face}. The denominator is a nonzero constant by Lemma~\ref{lem:line}. Extend the map by zero in other dimensions and use the signed change of basis of Section~\ref{sec:face}.

Every adjacent pair in $v_1$ reverses a chosen arrow of $F$. Thus whenever $v_1$ occurs in a placed quadratic exchange~\eqref{eq:swap}, its coefficient contains the factor of that arrow. Repeated colours cannot occur in this dimension. It follows that $\mathcal L_F$ descends to $\Yp$ and that $\mathcal L_F(r_{F,m})=t^m$.

Consider a decorated relation for another face $G$, placed between arbitrary words in dimension $\mathbf d_F$. Necessarily $D_G\subseteq D_F$. Some $\beta\in G$ lies outside $F$, since a simple directed cycle contains no smaller cycle and the listed cyclic words are distinct. By Lemma~\ref{lem:cuts}, multiplication by $L_\beta$ kills the placed relation modulo the quadratic exchanges. All colours occur once, so the labels of its variables are unchanged by the placement. Applying $\mathcal L_F$ multiplies the result of the test by the nonzero scalar $\lambda_F(L_\beta)$. The placed relation therefore has zero test value.

A placement of $F$ itself in this dimension has empty exterior words. Consequently $\mathcal L_F$ kills $\Yp_{>0}\JJ+\JJ\Yp_{>0}$. Lemma~\ref{lem:cuts} gives spanning in the quotient. The maps $\mathcal L_F$ take the proposed spanning family to the separate monomial bases of $\bigoplus_{F\in\mathcal F}K[t]$, proving independence.
\end{proof}

\begin{cor}\label{cor:group}
For each distinct vertex set $D$ of a face, use all simultaneous polar coefficients of the single current
\[
 \sum_{F:\,D_F=D}\mathcal E_F(z).
\]
Together with the quadratic exchanges these present $Y_{\rm face}^+$. Among families of currents each homogeneous in one dimension vector, the minimum number of additional currents is respectively $1,1,3,6,6$ in the order of Table~\ref{tab:faces}.
\end{cor}
\begin{proof}
For two different faces $F,G$ on $D$, the preceding choice of $\beta$ gives a unit modulo $I(F)$ in $I(G)$. Thus the ideals $I(F)$ on $D$ are pairwise comaximal. The Chinese remainder theorem gives a polynomial congruent to one modulo $I(F)$ and to zero modulo all the others. By Lemma~\ref{lem:cuts}, multiplying the summed relation by it isolates $R_F$ modulo the quadratic exchanges. All polynomial decorations are available by varying the polar indices independently. Conversely every nonzero dimension component of the relation quotient in Theorem~\ref{thm:main} requires a generator in that dimension. Counting the distinct supports gives the assertion. On $\mathbb F_1$ they are $\{1,2,3,4\}$, $\{1,3,4\}$ and $\{2,3,4\}$, each occurring twice.
\end{proof}

A current here supplies a family indexed by all its variables. Minimality of individual coefficients in~\eqref{eq:one} refers to the smaller family obtained by varying only one index per face. This explains how the shorter cyclic currents of Section~\ref{sec:examples} can generate all the plane and square relations.
\section{The kernel on one crystal}\label{sec:action}

We prove~\eqref{eq:kernels} by testing two kinds of matrix entries. For the face relations, a nonzero entry would require the newly added atoms to satisfy all the weight equations of the face. The two complementary chains of Lemma~\ref{lem:interval} exclude such a configuration. For the reverse inclusion, we evaluate arbitrary words on sets of pairwise incomparable atoms.

\subsection{Exchanging two additions}

Lemma~\ref{lem:resonance} ensures that the factors in~\eqref{eq:edges} are defined and nonzero. Suppose two different atoms $a,b$ of colours $i,j$ are both addable to $J$. They are incomparable and remain addable after one adds the other. The two orders have ratio
\begin{equation}\label{eq:diamond}
 \frac{E(J,b)E(J+b,a)}{E(J,a)E(J+a,b)}
   =\frac{k_{ab}}{k_{ba}}=-\varphi_{ij}(t_a-t_b).
\end{equation}
For $i\ne j$ the minus sign comes from the inversion sign. For $i=j$ the same sign comes from the denominator, and $\varphi_{ii}=1$.

\begin{lem}\label{lem:exchange}
The operators~\eqref{eq:raise} satisfy~\eqref{eq:quadratic}. Any other action of the form~\eqref{eq:raise} with nonzero transition coefficients and the ratios~\eqref{eq:diamond} is conjugate to it by a diagonal change of basis.
\end{lem}
\begin{proof}
Fix an initial state $J$ and a final state $J'$ differing by two additions. If the current variable $z$ acts at the step adding $a$, the mode $r$ contributes $t_a^r$ besides the transition coefficient. Multiplication by $z^h$ before polar extraction shifts this mode to $r+h$ and therefore inserts $t_a^h$ for $h\ge0$. Thus the polynomial multiplying a word of currents is evaluated at the coordinates of the atoms assigned to its slots.

Assign atoms $a,b$ of colours $i,j$ to the slots $z,w$ of~\eqref{eq:quadratic}. When both orders occur, the two contributions for this assignment have a common mode factor. After factoring it out, their sum is
\[
 A_{ji}(t_b-t_a)E(J,b)E(J+b,a)
 +A_{ij}(t_a-t_b)E(J,a)E(J+a,b)=0
\]
by~\eqref{eq:diamond}. For $i=j$ this cancellation holds separately for the two assignments of atoms to slots. If only one order occurs, the two new atoms form a cover. Indeed $J'\setminus J$ is order-convex, meaning that it contains every atom between two of its members. Renaming the slots if necessary, let $a$ be added first. Then $b=a\alpha$ for an arrow $\alpha:i\to j$. Only $E_j(w)E_i(z)$ can contribute, and its multiplier $A_{ij}(t_a-t_b)$ vanishes.

For the second assertion denote the other coefficients by $E'(J,a)$. Given a state $L$, multiply $E'(J,a)/E(J,a)$ along any addition order from $\varnothing$ to $L$, calling the result $g_L$. The common ratios~\eqref{eq:diamond} make this product unchanged under consecutive interchanges of incomparable atoms. These interchanges connect all addition orders, since one can move the first required atom to the front and then proceed inductively on the remaining atoms. Thus $g_L$ is well defined and nonzero. For the diagonal operator $G\ket{L}=g_L\ket{L}$ the other raising operators are $G\rho_o(e_{i,r})G^{-1}$.
\end{proof}

The ratio~\eqref{eq:diamond} is the rational positive exchange of~\cite[(3.16)--(3.17)]{GLY}, with the bond sign in~\cite[note at (4.11)]{LY}. The choice of a vertex normalisation for the weights is immaterial for this comparison, as suggested in~\cite[(4.28)--(4.31)]{LY}. To see this, let $\partial$ be the incidence matrix with $+1$ at the head and $-1$ at the tail of an arrow, and $w$ the column of weights. For $s=(s_i)_{i\in I}\in K^I$, the additional condition $\partial w'=0$ of~\cite[(2.1)--(2.2)]{GLY} can be achieved over $K$ by
\[
 \partial\partial^{\mathsf t}s=-\partial w,\qquad s_o=0,\qquad w'=w+\partial^{\mathsf t}s .
\]
The underlying graph is connected, so its Laplacian has kernel the constants. As the entries of $\partial w$ sum to zero, the displayed equations determine $s$ uniquely. The change in weight along any path telescopes. Thus all periods and face sums are unchanged, and $t'_a=t_a+s_{i_a}$. In particular $t_a-t_b+w_\alpha$ is unchanged for $\alpha:i_a\to i_b$, as is each equal-colour difference. All transition coefficients therefore stay fixed. Writing $\rho'_o$ for the shifted action and $\rho_o$ for the original one, we have
\[
 \rho'_o(e_{i,r})=\sum_{h=0}^{r}\binom{r}{h} s_i^{\,r-h}\rho_o(e_{i,h}).
\]
The inverse translation uses $-s$. The change preserves the vacuum condition because $s_o=0$. It is a change of spectral parameters over $K$ and need not come from integral torus characters.

\subsection{Excluding an aligned face}

\begin{prop}\label{prop:aligned}
All coefficients of~\eqref{eq:face} act by zero on $V_o$.
\end{prop}
\begin{proof}
Fix a face $F$. A nonzero matrix entry would go from $J$ to $J'\supset J$, with $J'\setminus J$ containing exactly one atom $a_i$ of each colour $i$ on $F$ and no others. On this entry multiplication by $z_i$ in a current coefficient raises a mode index by one, multiplying the entry by $t_{a_i}$. In the variables of Section~\ref{sec:face} this amounts to $x_i=-t_{a_i}$. Since each colour occurs only once, this evaluation holds for every rotation with the same assignment of coordinates.

By Lemma~\ref{lem:cuts}, multiplying the face vector by $x_j-x_i+w_\alpha$ for any chosen arrow $\alpha:i\to j$ gives a quadratic consequence. Returning to signed currents, the corresponding multiplier is $z_i-z_j+w_\alpha$. Lemma~\ref{lem:exchange} forces the resulting matrix entry to vanish. Since the original entry was nonzero and the multiplier acts by a scalar, we obtain
\begin{equation}\label{eq:alignment}
 t_{a_j}=t_{a_i}+w_\alpha\qquad(\alpha:i\to j\text{ on }F).
\end{equation}
Lift the face starting at the column of any one of its atoms. Lemma~\ref{lem:columns} and~\eqref{eq:alignment} identify its successive lifted vertices with the columns of the other atoms. At each such vertex $u$ the sole new atom has level $n_u(J)$, because both ideals occupy initial segments of the column.

For a lifted face arrow $\alpha:u\to v$, equations~\eqref{eq:steps}--\eqref{eq:match} say that the arrow extends the new atom at $u$ to the new atom at $v$ if $H_\alpha(J)=0$. By Lemma~\ref{lem:matching} this happens on all but one arrow. The resulting saturated chain already uses every atom of $J'\setminus J$. Yet it is a complement of the one remaining arrow. Lemma~\ref{lem:interval} gives a second chain between the same endpoints with disjoint interior. It has at least one interior atom because every face has length at least three. Order-convexity would put this atom in $J'\setminus J$ as well, a contradiction.
\end{proof}

\subsection{Separating shuffle polynomials}

Let $U$ be a finite antichain of atoms, so its distinct members are pairwise incomparable. Its strict predecessors form the finite lower ideal
\[
 J_U=\{b\in\mathcal C_o:b<a\text{ for some }a\in U\}.
\]
This ideal is disjoint from $U$, and the atoms of $U$ can be added to $J_U$ in any order. Write $[\ket{L}]\,v$ for the coefficient of $\ket{L}$ in $v\in V_o$. If $y\in\mathfrak F^+$ is homogeneous of dimension $\sum_{a\in U}\mathbf e_{i_a}$, then
\begin{equation}\label{eq:detect}
 [\ket{J_U\cup U}]\,\rho_o(y)\ket{J_U}
 =\left(\prod_{a\in U} E(J_U,a)\right)
       \Phi(y)\big|_{x_a=-t_a,\ a\in U}.
\end{equation}
Here the atoms of each colour label the variables of that colour in any order. For a word, assign its positions bijectively to the atoms, respecting colours. A pair $a,b$ with $a$ to the left of $b$ contributes $k_{ab}$, since $b$ has already been added when $a$ acts. Pairs involving the initial ideal give the prefactor. Summing over assignments gives precisely the signed shuffle, with each assignment counted once even in repeated colours. This proves~\eqref{eq:detect} by linearity.

\begin{lem}\label{lem:grid}
Fix $N\ge1$ and a list of colours $i_1,\ldots,i_N$, allowing repetitions. As $(a_1,\ldots,a_N)$ runs over ordered lists of pairwise incomparable atoms with $i_{a_j}=i_j$ for $1\le j\le N$, the tuples $(t_{a_1},\ldots,t_{a_N})$ are Zariski dense in affine $N$-space over $K$.
\end{lem}
\begin{proof}
Represent a nonzero period by a walk based at $o$. Replace each reverse traversal by a complementary path. Its weight is the negative of the weight of the reversed arrow, so we obtain a directed closed walk with nonzero weight. Take a positive power to make its degree a positive integer $L$, and call the resulting walk $P$ and its weight $\eta\ne0$. Fix a directed path $p_i$ from $o$ to each $i\in I$, with weight $\tau_i$. For integers $0\le m\le M$ consider
\[
 a(i,m;M)=[P^m\omega_o^{L(M-m)}p_i],\qquad
 d(a(i,m;M))=LM+d(p_i),\qquad t_{a(i,m;M)}=m\eta+\tau_i .
\]
The compensating power of the face loop keeps the degree independent of $m$ without changing the weight. Two comparable atoms in this family are joined by a path of degree at most
$\max_i d(p_i)-\min_i d(p_i)$. The weights of such paths form a finite set independent of $M$. For each pair of colours only finitely many integer differences $m-m'$ can give one of these weights in either direction, since $\eta\ne0$. Consequently there is a uniform bound $B$ such that $|m-m'|>B$ ensures incomparability.

Let $f\in K[X_1,\ldots,X_N]$ vanish on all the stated tuples. Choose $D\ge0$ bounding its degree in each variable. For each slot $j$ choose an interval of $D+1$ consecutive nonnegative integers. Separate the intervals by more than $B$ and choose $M$ large enough to contain them in $[0,M]$. With $m_j$ varying independently in the $j$th interval, the atoms $a(i_j,m_j;M)$ are pairwise incomparable. The coordinates $m_j\eta+\tau_{i_j}$ take $D+1$ distinct values in each slot. Hence $f$ vanishes on the entire Cartesian product of these sets, and successive one-variable interpolation gives $f=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kernel}]
Lemma~\ref{lem:exchange} and Proposition~\ref{prop:aligned} give an action of $Y_{\rm face}^+$, so $\ker\Phi\subseteq\ker\rho_o$ by Theorem~\ref{thm:main}. Conversely, write $y\in\ker\rho_o$ as a finite sum of components $y_{\mathbf d}$. For $\mathbf d\ne0$ choose an antichain $U$ with these colour multiplicities. Only $y_{\mathbf d}$ can contribute to the entry from $J_U$ to $J_U\cup U$. As the prefactor in~\eqref{eq:detect} is nonzero, $\Phi(y_{\mathbf d})$ vanishes at $x_a=-t_a$ for every such $U$. Negation preserves Zariski density, so Lemma~\ref{lem:grid} gives $\Phi(y_{\mathbf d})=0$. The vacuum-to-vacuum entry detects the scalar component. Taking the common quotient in~\eqref{eq:kernels} and applying Theorem~\ref{thm:main} gives the stated isomorphisms.
\end{proof}
\section{The positive vacuum quotient}\label{sec:vacuum}

Theorem~\ref{thm:vac} describes all linear dependencies among raising words applied to the vacuum. For $i\in I$ and $p(s)=\sum_{r\ge0}p_rs^r\in K[s]$ write $e_i(p)=\sum_{r\ge0}p_re_{i,r}$. The only addition to the empty ideal has colour $o$ and coordinate zero, so the map in~\eqref{eq:vac} is well defined. Denote it by $\theta_o:M_o\to V_o$. Distinct elements of $\Add_i(J)$ are incomparable and thus have distinct coordinates by Lemma~\ref{lem:columns}. Given $a\in\Add_i(J)$, choose $p$ to be $1$ at $t_a$ and $0$ at the other coordinates. Then $e_i(p)\ket{J}=E(J,a)\ket{J+a}$ in $V_o$. Every transition coefficient is nonzero, and a linear extension of any finite ideal gives a legal sequence of additions. Hence $\theta_o$ is surjective.

For injectivity, group the dimension vectors by size $|\mathbf d|=\sum_{i\in I}d_i$. The vacuum relations leave at most one spanning vector in each of sizes zero and one, so surjectivity gives an isomorphism in these sizes. Suppose that $\theta_o$ is an isomorphism through size $n\ge1$. For $|J|\le n$ write $\ket{J}$ also for its unique lift to $M_o$ in that size. In $M_o$ we may therefore use~\eqref{eq:raise} whenever its output has size at most $n$. To control the next size we first express $e_i(p)\ket{J}$, $|J|=n$, in terms of finitely many values of $p$. A face relation will then exclude each point that does not correspond to a legal addition.

\subsection{The possible coordinates of the last addition}

\begin{lem}\label{lem:recurrence}
Under the induction hypothesis, for $|J|=n$ and $i\in I$ there is a finite set $T_i(J)\subset K$ and there are nonzero vectors $v(J,i,t)\in M_o$ of size $n+1$, indexed by $t\in T_i(J)$, such that
\begin{equation}\label{eq:eval}
 e_i(p)\ket{J}=\sum_{t\in T_i(J)}p(t)\,v(J,i,t)
 \qquad (p\in K[s]).
\end{equation}
If $t\in T_i(J)$ is not the coordinate of any $b\in\Add_i(J)$, then for \emph{every} maximal atom $a$ of $J$ there is an arrow $\alpha:i_a\to i$ with $t=t_a+w_\alpha$.
\end{lem}
\begin{proof}
Take any maximal $a$, put $j=i_a$ and $U=J-a$. Choose $q(s)$ equal to $1$ at $t_a$ and zero on the other coordinates in $\Add_j(U)$. For the sequence $X_r=e_{i,r}\ket{J}$ let $S$ act by $(SX)_r=X_{r+1}$. Apply~\eqref{eq:quadratic} on $\ket{U}$ with $q$ in the $j$ slot and mode $r$ in the $i$ slot. Expanding only the first addition in time on each side gives
\begin{equation}\label{eq:rec}
 E(U,a)\big(A_{ji}(t_a-S)X\big)_r
 =-\sum_{b\in\Add_i(U)} t_b^r E(U,b)\,
 e_j\big(q(s)A_{ij}(t_b-s)\big)\ket{U+b}.
\end{equation}
Indeed, the polynomial $q$ selects $a$ in the first order, and every further shift in that slot then contributes $t_a$. In the other order a shift of the first acting letter contributes $t_b$, while shifts of the last letter remain in its polynomial. The vectors multiplying $t_b^r$ on the right are independent of $r$.

If $i\ne j$, every $b$ on the right is incomparable with $a$, hence still addable to $J$. The numbers $t_b$ are distinct and avoid the roots of $A_{ji}(t_a-s)$ by Lemma~\ref{lem:resonance}. Those roots, $t_a+w_\alpha$ for $\alpha:j\to i$, are also distinct by the same lemma. Thus $X$ is annihilated by the squarefree polynomial
\[
 A_{ji}(t_a-S)\prod_{b\in\Add_i(U)}(S-t_b).
\]
For a constant annihilator the sequence is zero. Otherwise the Chinese remainder theorem applied to the $K[S]$-module generated by $X$ decomposes $X$ into sequences annihilated by the individual linear factors. A sequence killed by $S-t$ has the form $t^r v$ for $r\ge0$, including the case $t=0$ by our convention. This gives~\eqref{eq:eval} without derivative terms.

If $i=j$ then $A_{ii}=1$. Take the linear combination of~\eqref{eq:rec} with the coefficients of $q$ in the index $r$. On the right only $b=a$ survives. This gives
$2E(U,a)e_i(q)\ket{J}=0$, so the $b=a$ term of~\eqref{eq:rec} vanishes for every $r$. All remaining $b$ are addable to $J$.

Omit zero vectors from the resulting sum. Interpolating on the union of any two candidate supports proves uniqueness of both the points and the vectors in~\eqref{eq:eval}. The argument works for every maximal $a$, so each point outside the addable coordinates must arise from an arrow out of each such $a$.
\end{proof}

\subsection{A missing predecessor forces a face relation}

\begin{lem}\label{lem:excluded}
Every coordinate in $T_i(J)$ comes from an atom of $\Add_i(J)$.
\end{lem}
\begin{proof}
Suppose $t$ is an exception. For every maximal $a$ choose $\alpha$ as in Lemma~\ref{lem:recurrence}. The atoms $a\alpha$ have colour $i$ and coordinate $t$, hence belong to one column. Each is missing from $J$ by maximality of $a$. In fact each is the first missing atom in that column. If $a$ has level $\ell$, then $a\alpha$ has level $\ell+h_\alpha$. Provided this level is positive, appending a complement of $\alpha$ at the preceding level gives an atom of level
$\ell+h_\alpha-1+(1-h_\alpha)=\ell$
in the column of $a$ by~\eqref{eq:steps}. This atom is $a$ itself, so the preceding level belongs to $J$. Consequently all these $a\alpha$ are the same atom $b$.

Call an immediate predecessor of $b$ a parent. Every maximal atom of $J$ is now a parent of $b$. Conversely, each parent in $J$ must be maximal there since distinct parents are incomparable. Some parent is missing because $b$ is not addable.

Connect a representative of $b$ ending through a present parent to one ending through a missing parent by F-term moves. At the first change from a present to a missing parent the move must involve the final arrow. Otherwise it preserves the class of the prefix before that arrow. This gives two complements of an arrow out of colour $i$, with a common starting atom $c$, of the form
\[
 c\longrightarrow\cdots\longrightarrow x\longrightarrow b,
 \qquad
 c\longrightarrow\cdots\longrightarrow y\longrightarrow b,
 \qquad x\in J,\quad y\notin J.
\]
By Lemma~\ref{lem:interval} these are the only two saturated chains from $c$ to $b$. Any member of $J$ above or equal to $c$ is below a maximal member, hence below a present parent in this interval. The only such parent is $x$. It follows that
\[
 \{a\in J:c\le a\}=[c,x],\qquad J'=J\setminus[c,x]\in\mathcal J_o .
\]

Let $F$ be the face obtained by closing the first chain with the omitted arrow. If $k$ is its length, write that chain as $c=a_1,\ldots,a_{k-1}=x,a_k=b$. The selected colours are distinct by Table~\ref{tab:faces}. The coordinates satisfy the face equations, including the closing equation by the zero face sum. Each $a_\ell$ is the first missing atom of its column in $J'$. Indeed the deletion removes one top level from each of $k-1$ distinct columns and leaves the column of $b$ unchanged. Since $J\setminus J'$ is precisely the chain $[c,x]$, we may restore it in the displayed order. Only $c$ among the selected atoms is addable to $J'$.

For $0\le m\le k-1$ put $J_m=J'\cup\{a_1,\ldots,a_m\}$, so $J_{k-1}=J$. For each $1\le\ell\le k$ and corresponding colour $j=i_{a_\ell}$ choose $p_j\in K[s]$ with value $1$ at $t_{a_\ell}$ and zero at every other coordinate in
$\bigcup_{m=0}^{k-2}\{t_d:d\in\Add_j(J_m)\}$.
For $j=i$ also prescribe zeros at $T_i(J)\setminus\{t\}$. These are finite interpolation conditions. Apply the relation
\[
 \left[\prod_{j\in F} z_j^{-1}\right]
 \left(\prod_{j\in F}p_j(z_j)\right)\mathcal E_F(z)\ket{J'}=0,
\]
where $j\in F$ ranges over the vertices. It is a finite linear combination of the polar coefficients in~\eqref{eq:face}. Expand each decoration into monomials. Before the last step all outputs have size at most $n$, so for $u\ge0$ a factor $z_j^u p_j(z_j)$ at an addition of $d$ evaluates to $t_d^u p_j(t_d)$. At the last step the same evaluation rule follows from~\eqref{eq:eval}.

The first missing atom is the only possible addable atom in its column, and the coordinate and colour determine the column. Hence every rotation except the one adding $c$ first vanishes at its first step. In the surviving rotation $v_\nu$ the polynomials select successively $a_1,\ldots,a_{k-1}$ and then $t$. At $x_{i_{a_\ell}}=-t_{a_\ell}$ for $1\le\ell\le k$, the chosen edge forms vanish. Lemma~\ref{lem:line} shows that every other internal arrow gives a nonzero factor. In particular $C_\nu$ in~\eqref{eq:face} is nonzero at the selected coordinates.

Thus the remaining term is $v(J,i,t)$ multiplied by a sign, a nonzero face coefficient and the $k-1$ nonzero transition coefficients. This contradicts the definition of $T_i(J)$.
\end{proof}

In Figure~\ref{fig:interval} let $J$ consist of $p,[b],[bc],[bcd],[bcde]$. The attempted last addition is $q$, and the missing parent is $[hd]$. Removing the selected chain leaves the empty ideal. The surviving rotation of the hexagon is $[165432]$ in the current notation of Section~\ref{sec:examples}. Its coefficient is $hijk$ up to sign. For example the arrow $h$ and the segment $bc$ have different weights, although both end in colour $4$ and have degree $1/3$. This is the nonvanishing test in the preceding proof.

\subsection{Identifying the last steps}

\begin{proof}[Proof of Theorem~\ref{thm:vac}]
Apply $\theta_o$ to~\eqref{eq:eval} and compare with~\eqref{eq:raise}. Interpolation shows that every $b\in\Add_i(J)$ gives a point $t_b\in T_i(J)$ and
$\theta_o(v(J,i,t_b))=E(J,b)\ket{J+b}$.
By Lemma~\ref{lem:excluded} there are no other points. As every word of length $n+1$ acts by a final generator on size $n$, the vectors
$v_{L,a}=v(L-a,i_a,t_a)$,
over all ideals $L$ of size $n+1$ and their maximal atoms $a$, span the next size.

For two different maximal atoms $a,b$ of $L$, set $U=L\setminus\{a,b\}$, $i=i_a$ and $j=i_b$. Apply~\eqref{eq:quadratic} to $\ket{U}$. Select the prescribed coordinate in each slot by interpolation on the addable coordinates of the corresponding colour in $U,U+a,U+b$. Even in equal colour this works since $a,b$ are incomparable and have distinct coordinates in that case. Expanding both orders gives
\[
 A_{ji}(t_b-t_a)E(U,b)v_{L,a}
 +A_{ij}(t_a-t_b)E(U,a)v_{L,b}=0.
\]
Both coefficients are nonzero by Lemma~\ref{lem:resonance}, so the two vectors are proportional.

Thus we have at most one spanning vector for each $L$. Surjectivity onto the independent crystal states gives equality in each dimension vector. The number of states of fixed size is finite by finite branching from the empty ideal. This completes the induction and proves the character formula.
\end{proof}

\subsection{The short relations and state counts}

For the weights of Corollary~\ref{cor:short}, the single projected cyclic family~\eqref{eq:tri} or~\eqref{eq:sq} and the quadratic exchanges already give the character in Theorem~\ref{thm:vac} in every size. Galakhov, Li and Yamazaki~\cite[Appendix~D, pp.~61--62]{GLY} report agreement through size five for (D.2) and (D.3) and discuss the need for higher relations. Our conclusion concerns the rational expressions (D.2), the simultaneous polar projection and the left ideal in~\eqref{eq:vac}. It uses neither a multiplicative current relation nor a quotient by additional conditions on the vacuum.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{7pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Size &0&1&2&3&4&5&6&7&8\\
\midrule
$\mathbb P^2$ &1&1&3&6&13&24&48&86&160\\
$\mathbb F_0$ &1&1&2&5&10&18&32&59&106\\
$\mathbb F_1$ &1&1&2&4&9&18&35&70&143\\
$\mathrm{dP}_2$ &1&1&2&6&13&28&52&94&169\\
$\mathrm{dP}_3$ &1&1&2&4&7&14&26&44&73\\
\bottomrule
\end{tabular}
\caption{Dimensions of the positive vacuum module in total sizes zero through eight, with origin $o=1$ in each model.}\label{tab:states}
\end{table}

Table~\ref{tab:states} can be computed without choosing numerical weights. Begin with the set $\mathcal L_0=\{\varnothing\}$ of ideals of size zero and iterate
\[
 \mathcal L_{m+1}=\{J+a:J\in\mathcal L_m,\ i\in I,\ a\in\Add_i(J)\}.
\]
Count each resulting set only once. After the first step, the candidates are the one-arrow extensions of atoms already present. For each candidate enumerate its representatives by closing under F-term moves, a finite calculation by positivity of degree. Deleting the last arrow of each representative gives all the parents, which must be present. For example, in the plane there are three atoms one step from the origin. A size-three ideal either contains two of them, giving three choices, or repeats one of the three parallel-arrow indices at the next step, giving $ad,be,cf$ in Table~\ref{tab:faces}. This gives three more choices. A path using two different indices has two parents by the F-term move and would require at least four atoms.
\section{Residues and the mixed crystal module}\label{sec:mixed}

To prove Theorem~\ref{thm:mixed} we must locate the poles of the Cartan eigenvalues. A denominator from one column can cancel a numerator from another. We first count these factors by a local identity for the empty ideal, obtained from the projective resolution of a vertex simple. The quantities $H_\alpha(J)$ in~\eqref{eq:match} then give the count for any ideal $J$.

\subsection{An identity at a lifted vertex}

\begin{lem}\label{lem:euler}
Let $v$ be a lifted vertex, with $d_v$ incoming and $d_v$ outgoing arrows. Then
\begin{equation}\label{eq:euler}
 \#\{\alpha:u\to v:h_\alpha=0\}
 -\#\{\beta:v\to w:h_\beta=1\}
 =1-[v=\widetilde o].
\end{equation}
Equivalently, $\sum_{\alpha\text{ incident to }v}h_\alpha=d_v-1+[v=\widetilde o]$.
\end{lem}
\begin{proof}
The arrows alternate in direction around $v$ because consecutive ones belong to a directed face. Let $i$ be the colour below $v$. Use the tiling with the two colours of the dual graph exchanged, so that every quiver arrow is reversed. The consistency and convexity verified in Section~\ref{sec:paths} persist under this operation. Apply Davison's graded projective resolution~\cite[Theorem~4.1, (2), pp.~8--9]{D} of the simple right module at $i$ on this torus. This simple has dimension one at $i$ and zero elsewhere, and all arrows act by zero. Working in the opposite tiling turns a prescribed ending of a path in our quiver into a prescribed beginning in the right modules of~\cite{D}.

Choose a path from $\widetilde o$ to $v$ of least degree $r_v$ and reverse it in the opposite tiling. Take the homogeneous component of the resolution indexed by this reversed path. The grading here records the path class in the groupoid obtained by inverting arrows. The dimension test following~\cite[(2)]{D} says that a summand generated by a path contributes one if the reversed class has a representative with that prefix, and zero otherwise. By cancellation, equality of directed paths in the groupoid gives equality of path classes. In homological degrees $0,1,2,3$ the contributions are as follows.

\begin{itemize}
\item The full projective contributes one.
\item A reversed incoming arrow $\alpha:u\to v$ occurs as a prefix exactly when $r_v=r_u+d_\alpha$, that is, $h_\alpha=0$.
\item For an outgoing $\beta:v\to w$ the corresponding prefix is a reversed complement of $\beta$. It occurs exactly when $r_v=r_w+1-d_\beta$, that is, $h_\beta=1$.
\item A full face loop cannot occur as a prefix of a least-degree path.
\end{itemize}
The two middle equivalences use Lemma~\ref{lem:columns}. Equality of degrees permits the required concatenation, while any shorter initial path to the preceding vertex would contradict minimality. The simple contributes one only for the trivial path, hence precisely at $\widetilde o$. The alternating sum gives~\eqref{eq:euler}.
\end{proof}

\subsection{The finite poles}

\begin{prop}\label{prop:poles}
For each $J$ and $i$ the finite poles of $B_i(J,z)$ are simple and occur exactly at the coordinates of $\Add_i(J)\cup\Rem_i(J)$. These atoms have pairwise distinct coordinates.
\end{prop}
\begin{proof}
Every finite pole is a candidate from the origin or from a denominator in~\eqref{eq:cartan}. Such a denominator comes from an arrow ending at colour $i$, hence the candidate has the form $t_v$ at a lift $v$ of $i$. The vacuum zero $-C$ is different from every $t_v$, since the latter are homogeneous linear forms in equivariant parameters and $C\in\mathbb Q^\times$. By Lemma~\ref{lem:columns}, a fixed coordinate in colour $i$ specifies just one lift.

Write $n_u=n_u(J)$ at every lifted vertex $u$. Since $H_\alpha(J)=h_\alpha+n_u-n_v$ for $\alpha:u\to v$, the denominator multiplicity minus the numerator multiplicity at $z=t_v$ is
\begin{equation}
 [v=\widetilde o]+\sum_{\alpha:u\to v} n_u-\sum_{\beta:v\to w}n_w
   =1-d_v+\sum_{\alpha\text{ incident to }v}H_\alpha(J).
 \label{eq:poles}
\end{equation}
Indeed, each incoming arrow gives a denominator factor for every occupied level of its tail. Each outgoing arrow gives a numerator factor for every occupied level of its head. The equality uses Lemma~\ref{lem:euler} and cancellation of the $n_v$ terms.

Consecutive arrows around $v$ share a face. By Lemma~\ref{lem:matching} they cannot both have $H_\alpha(J)=1$. Hence the sum on the right is at most $d_v$. There is a pole precisely at equality, and then its order is one. Equality requires alternation on the cycle of $2d_v$ arrows. Thus the arrows with value one are either all incoming or all outgoing. Increasing $n_v$ by one subtracts one from each incoming value and adds one to each outgoing value. By Lemma~\ref{lem:matching}, this increase is legal exactly in the first pattern.

In the second case $n_v$ can decrease by one provided it is positive. If $n_v=0$, then $H_\alpha=0$ on incoming arrows forces $h_\alpha=0$ there, and $H_\beta=1$ on outgoing arrows forces $h_\beta=1$ there. Lemma~\ref{lem:euler} would give $v=\widetilde o$. But each incoming step at $\widetilde o$ has $h_\alpha>0$ by~\eqref{eq:steps} and $r_{\widetilde o}=0$. Thus the second pattern is equivalent to removability. The two patterns are disjoint. This proves both the pole and distinctness assertions.
\end{proof}

\subsection{Verification of the mixed relations}

For $a\in\Add_i(J)$ set $F(J,a)=R(J,a)/E(J,a)$. It is nonzero by Proposition~\ref{prop:poles}. Our normalisation uses $E(J,a)F(J,a)=R(J,a)$, as in~\cite[(6.6), (6.61)--(6.63), (6.75)]{LY} for vertices without loops. We specify the lowering coefficient directly to fix its phase.

The Cartan modes commute because they act diagonally. Adding $b$ of colour $j$ multiplies $B_i(J,z)$ by $\varphi_{ij}(z-t_b)$, and the shift $S$ on the corresponding root mode multiplies its contribution by $t_b$. Clearing the denominator of this ratio gives the two Cartan exchanges in~\eqref{eq:mixed}, using the reciprocal change for removal.

For distinct simultaneously addable $a,b$ of colours $i,j$, set $\phi=\varphi_{ij}(t_a-t_b)$. Then
\begin{equation}\label{eq:ratios}
 \frac{R(J+b,a)}{R(J,a)}=\phi,\qquad
 \frac{R(J+a,b)}{R(J,b)}=\phi^{-1}.
\end{equation}
The evaluations are regular and nonzero by Lemma~\ref{lem:resonance}. Comparing the order $b,a$ with $a,b$ gives a ratio $\phi^2$ for the products of residues and $-\phi$ for the products of raising amplitudes by~\eqref{eq:diamond}. Thus $F/E=R/E^2$ has equal products along the two paths to $J+a+b$. As in Lemma~\ref{lem:exchange}, any two legal orders of addition are related by such interchanges. Consequently the recursion
\[
 \gamma_{\varnothing}=1,\qquad
 \gamma_{J+a}=\gamma_J\,\frac{F(J,a)}{E(J,a)}
\]
defines nonzero scalars independently of the addition order. Let $\Gamma$ be the diagonal operator with these entries. With ordinary transpose in the state basis,
\begin{equation}\label{eq:gamma}
 \Gamma\ket{J}=\gamma_J\ket{J},\qquad
 f_{i,m}=\Gamma^{-1}\rho_o(e_{i,m})^{\mathsf t}\Gamma .
\end{equation}
Indeed the coefficient for removing $a$ from $J+a$ is then $t_a^m E(J,a)\gamma_{J+a}/\gamma_J$. All matrices have finite support in each row and column, so transposing the raising relations gives the reversed pure relations. The symmetric bilinear form in which the states are orthogonal with squared lengths $\gamma_J$ is nondegenerate. The Cartan modes are self-adjoint, and the raising and lowering modes are adjoint to one another. Over an algebraic closure the basis $\gamma_J^{-1/2}\ket{J}$ makes the two amplitudes at mode zero equal, with square $R(J,a)$ on each edge.

For a move from $J+b$ to $J+a$, with distinct $a,b$ as above, the coefficient of $e_{i,r}f_{j,m}+f_{j,m}e_{i,r}$ is $t_a^rt_b^m$ times
\[
 F(J,b)E(J,a)+E(J+b,a)F(J+a,b)=0
\]
because the ratio of the second summand to the first is $(-\phi)\phi^{-1}$ by~\eqref{eq:diamond} and~\eqref{eq:ratios}. A legal addition and removal of distinct atoms in succession always give such a pair of orders. If the atoms were comparable, either the removal would leave a successor in the state or the addition would require the removed atom.

On the diagonal, each available atom contributes in just one order. Its residue is the same before and after its own addition because $\varphi_{ii}=1$. Thus the coefficient at $\ket{J}$ for $e_{i,r}f_{i,m}+f_{i,m}e_{i,r}$ is
\[
 \sum_{a\in\Add_i(J)\cup\Rem_i(J)}
 t_a^{r+m}\operatorname{Res}_{z=t_a}B_i(J,z)\,dz
       =[z^{-r-m-1}]B_i(J,z).
\]
The equality follows by partial fractions from Proposition~\ref{prop:poles}. The polynomial part of the expansion makes no contribution to this coefficient. This verifies~\eqref{eq:mixed}.

\subsection{Simplicity and the Laurent bound}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:mixed}]
We first prove simplicity. In a nonzero vector of finite support, choose a state $J$ of maximal size with nonzero coefficient. Fix an order for removing all its atoms. At each step take a polynomial combination of the lowering modes in the prescribed colour that selects the desired coordinate among all removal coordinates in the current finite support. A smaller state cannot survive all the removals. A state of the same size surviving them must have the same multiset of colours and coordinates as $J$. These data determine every occupied column size by Lemma~\ref{lem:columns}, so only $J$ survives. Every selected transition from it is nonzero, hence the submodule contains the vacuum. Theorem~\ref{thm:vac} now gives the whole module.

Let $V$ be any module as in the uniqueness assertion. The relations imposed on $v$ and Theorem~\ref{thm:vac} give a positive module map $\pi:V_o\to V$ sending the vacuum to $v$. Its image is initially just the span of the raising words applied to $v$. To show that $\pi$ intertwines the Cartan modes, start at the vacuum, where the claim holds by assumption. Suppose it holds on $\ket{J}$. Apply the Cartan exchange to $\pi\ket{J}$ and expand the action of $e_{j,r}$ as in~\eqref{eq:raise}. Set $D=\Add_j(J)$ and $u_a=\pi\ket{J+a}$ for $a\in D$. The shift $S$ acts by $t_a$ in each summand, so for every $r\ge0$ we obtain
\[
 \sum_{a\in D} t_a^r E(J,a)
 \big(A_{ji}(t_a-z)\Psi_i(z)u_a
       -A_{ij}(z-t_a)B_i(J,z)u_a\big)=0 .
\]
The set $D$ is finite and the vectors $u_a$ are fixed as $r$ varies. Thus the pointwise Laurent hypothesis gives a common upper bound for these finitely many series. If $D$ is nonempty, use the equations with $0\le r<|D|$. Their Vandermonde matrix is invertible by the distinctness of the $t_a$, and every $E(J,a)$ is nonzero. For each $a\in D$ we obtain
\[
 A_{ji}(t_a-z)\Psi_i(z)\pi\ket{J+a}
  =A_{ij}(z-t_a)B_i(J,z)\pi\ket{J+a}.
\]
In $V((z^{-1}))$ we may divide by the nonzero scalar polynomial $A_{ji}(t_a-z)$. This gives precisely the eigenvalue $B_i(J+a,z)$. Induction proves the Cartan assertion. Such division would not be justified on arbitrary doubly infinite coefficient sequences.

Finally, the mixed anticommutator gives
$f_{i,m}e_{j,r}w=[i=j]\psi_{i,m+r}w-e_{j,r}f_{i,m}w$
in both modules. Induction on the length of a raising word, starting with $f_{i,m}v=0$, proves that $\pi$ intertwines every lowering operator as well. Thus its image is a mixed submodule containing the cyclic vector $v$, and its kernel is a proper submodule of the simple module $V_o$. Hence $\pi$ is an isomorphism.
\end{proof}

\subsection{The positive half of a mixed quotient}\label{sec:reduction}

Return to the unreduced mixed algebra $\widetilde Y$ and the raising map $P:\mathfrak F^+\to\widetilde Y$ of Section~\ref{sec:raising}. For fixed $o$ and $C$, let $\pi_{o,C}:\widetilde Y\to\operatorname{End}_K(V_o)$ be the action from Theorem~\ref{thm:mixed}, pulled back along $\widetilde Y\to Y_{\rm face}$.

\begin{cor}\label{cor:reduction}
Under the assumptions of Theorem~\ref{thm:mixed}, let $L$ be any two-sided ideal with $P(I_{\rm face})\subseteq L\subseteq\ker\pi_{o,C}$. Then
\[
 \langle e\rangle_{\widetilde Y/L}\ \cong\ Y^+_{\mathrm{crys},o}(Q,W)\ \cong\ Y^+_{\rm face}
\]
by the identity on raising modes. In particular, this holds for the full crystal annihilator $L=\ker\pi_{o,C}$.
\end{cor}
\begin{proof}
Since $\pi_{o,C}P=\rho_o$, Theorem~\ref{thm:kernel} gives
\[
 I_{\rm quad}+I_{\rm face}\ \subseteq\ P^{-1}(L)\ \subseteq\ \ker\rho_o
   =I_{\rm quad}+I_{\rm face}.\qedhere
\]
\end{proof}

The retraction of Section~\ref{sec:ret} also applies before imposing the faces. Setting every lowering and Cartan mode to zero gives a left inverse to $\widetilde Y^+\to\widetilde Y$. For $\mathrm{dP}_3$ the cubic for $gik$ survives there by Section~\ref{sec:chords}, so crystal reduction is a proper quotient in this example.

The positive kernel is independent of $o$ and $C$. It is also unchanged by any choice of nonzero raising amplitudes with the exchange ratios~\eqref{eq:diamond}, since Lemma~\ref{lem:exchange} identifies these actions by diagonal conjugation. The corollary concerns only the raising subalgebras. In Section~\ref{sec:verma} we turn to the alternative proposal of~\cite[\S4.4]{LY} and compare the Shapovalov radical on $\widetilde Y^+$ with the crystal kernel.
\section{Highest weights for the quadratic algebra}\label{sec:verma}

We construct the module used in~\eqref{eq:shap} before taking any quotient by the face relations. This order is important. Constructing a form directly on the shuffle image would already set all face coefficients to zero. We will also separate two questions about Laurent bounds. To construct a Verma module we use a bound uniform in each degree. To determine its scalar vacuum coefficients we need only a bound for each vector.

From here through the proof of Theorem~\ref{thm:universal} we work in the generality of that theorem. Take any finite quiver with ordered vertices and no loops, over any field $K$ of characteristic zero, with arbitrary arrow weights in $K$. Use~\eqref{eq:shuffle}--\eqref{eq:quadratic} and~\eqref{eq:mixed}, keeping every root generator odd, with no fixed Cartan coefficient. Use the definitions of $\tau$, restricted modules and forms from Section~\ref{sec:main}. No potential is needed. In particular opposite arrows are allowed, and no common factors in the polynomial exchanges are cancelled. For these quivers $\widetilde\Phi$ is still well defined. Indeed the factors
\[
 k_{ij}(t,u)=(-1)^{[i>j]}A_{ij}(t-u)/(t-u)^{[i=j]}
\]
satisfy $A_{ji}(u-t)k_{ij}(t,u)+A_{ij}(t-u)k_{ji}(u,t)=0$, including when $i=j$. This suffices for the shuffle map to descend, without any assertion about generators of its kernel.

\subsection{Cartan modes and deletion of a letter}

For $i,j\in I$ put $a_{ij}=\#\{\alpha:i\to j\}$ and
\[
 \kappa_i(\gamma)=\sum_{j\in I}(a_{ij}-a_{ji})\gamma_j
 \qquad(\gamma\in\mathbb Z^I).
\]
This integer measures the change in the highest possible Cartan exponent. The rational factor $\varphi_{ij}(s)$ defined before~\eqref{eq:cartan} has leading exponent $a_{ij}-a_{ji}$ at infinity. Write $D_{ij}(s)=A_{ji}(-s)$ for its denominator, so $\varphi_{ij}=A_{ij}/D_{ij}$. Fix $\Lambda$ as in Section~\ref{sec:forms} and choose integers $h_i$ with $[z^q]\Lambda_i(z)=0$ for $q>h_i$.

For a word $w=e_{j_1,r_1}\cdots e_{j_n,r_n}$ let $S_a$ increment $r_a$ for $1\le a\le n$. The shifts act on labelled slots and follow the corresponding letters under a permutation. They commute, even when some colours coincide. We expand rational functions of $z-S_a$ at $z=\infty$. In particular each coefficient of $\varphi_{ij}(z-S_a)$ is a polynomial in $S_a$, since the leading coefficient of its denominator in $z$ is a nonzero scalar.

\begin{prop}\label{prop:verma}
There is a $\widetilde Y$-module $M(\Lambda)$ on $\Yp$ with highest vector $\Omega=1$. The raising generators act by left multiplication. The other actions are given by
\begin{align}
 \Psi_i(z)w\Omega
   &= \Lambda_i(z)\prod_{a=1}^n\varphi_{i j_a}(z-S_a)\,w\Omega,\label{eq:wordcartan}\\
 f_{i,m}e_{j,r}u\Omega
   &=[i=j]\psi_{i,m+r}u\Omega-e_{j,r}f_{i,m}u\Omega .\label{eq:recursive}
\end{align}
On its degree $\mathbf d$ component, $\Psi_i(z)$ has no exponents above $h_i+\kappa_i(\mathbf d)$. Every graded cyclic highest-weight module of weight $\Lambda$ with a common upper bound in each degree is a quotient of $M(\Lambda)$ by evaluating positive words on its highest vector, placed in degree zero.
\end{prop}

\begin{proof}
Start on free positive words. The commuting shifts in~\eqref{eq:wordcartan} give the degree bound and imply commutation of the Cartan modes. Isolating the first slot and clearing its denominator gives the Cartan--raising exchange. Consider a quadratic relation in adjacent slots of colours $i,j$ with mode labels $r,s$. With $S_a,S_b$ attached to those slots put $D=D_{ij}(S_a-S_b)$ and $N=A_{ij}(S_a-S_b)$. The relation reads
\begin{equation}\label{eq:slot}
 D e_{i,r}e_{j,s}+N e_{j,s}e_{i,r}=0 .
\end{equation}
In a word containing this relation each Cartan coefficient multiplies both terms by the same polynomial in the labelled shifts. The resulting expression is a linear combination of relations with shifted modes, so the Cartans act on $\Yp$.

To see that~\eqref{eq:recursive} descends, first apply $f_{\ell,m}$ to~\eqref{eq:slot} followed by an arbitrary suffix. When $\ell=i$ the terms deleting slot $a$ have coefficient $[z^{-1-m-r}]$ in the operator
\[
 D_{ij}(z-S_b)\Psi_i(z)e_{j,s}
 -A_{ij}(z-S_b)e_{j,s}\Psi_i(z).
\]
This vanishes by~\eqref{eq:mixed}. Interchanging the labels gives the cancellation for slot $b$ when $\ell=j$. For $i=j=\ell$ both cancellations apply. The terms deleting neither letter give~\eqref{eq:slot} applied to the lowered suffix. For a preceding word, use induction on its length in~\eqref{eq:recursive}, since Cartan coefficients preserve the quadratic ideal.

More explicitly, write $w_{\widehat a}$ for the word with slot $a$ omitted. For $j_a=i$ the term of $f_{i,m}w\Omega$ deleting that slot is
\begin{equation}\label{eq:delete}
 (-1)^{a-1}[x^{-1}]_\infty
 x^{m+r_a} \Lambda_i(x)
 \prod_{b>a}\varphi_{i j_b}(x-S_b)\, w_{\widehat a}\Omega ,
\end{equation}
where $[x^{-1}]_\infty$ denotes the coefficient of $x^{-1}$ in the expansion at infinity. This is~\eqref{eq:recursive} iterated through the first $a-1$ letters. In $f_{j,m}\Psi_i(z)w\Omega$ fix a coefficient in $z$ first. The shifts of surviving slots commute with deletion, and shifting the deleted $j$-slot increments $m$ by~\eqref{eq:delete}. The extra factor in~\eqref{eq:wordcartan} therefore becomes $\varphi_{ij}(z-S)$ with $S$ now shifting $m$. Clearing $D_{ij}(z-S)$ gives the Cartan--lowering exchange.

It remains to check $D f_{j,s}f_{i,r}+N f_{i,r}f_{j,s}=0$. Commute the left side past $e_{\ell,m}$ using~\eqref{eq:recursive}. The terms contracting slot $a$ for $\ell=i$ come from $[z^{-1-m-r}]$ in
\[
 D_{ij}(z-S_b) f_{j,s}\Psi_i(z)
 -A_{ij}(z-S_b)\Psi_i(z) f_{j,s},
\]
which vanishes by the exchange just proved. The same calculation for $b$ covers the other contraction. Thus this quadratic operator commutes with every raising mode. It kills $\Omega$ and hence kills the module.

Finally, in any module as in the last assertion, fix a homogeneous vector $v$ and consider the sequence $\Psi_i(z)e_{j,r}v$ over $r\in\mathbb N$. Its entries have a common upper bound in $z$. The exchange in~\eqref{eq:mixed} determines the sequence uniquely by division by $D_{ij}(z-S)$ at infinity. The leading coefficient is scalar, and each successive coefficient requires only finitely many forward shifts. This gives~\eqref{eq:wordcartan} on the positive span. Equation~\eqref{eq:recursive} makes that span stable under all lowerings. Cyclicity now proves surjectivity.
\end{proof}

\subsection{Vacuum coefficients and contravariance}

Let $\ell_\Lambda(a)=[\Omega]a\Omega$ for $a\in\widetilde Y$ acting on $M(\Lambda)$. We use ordinary symmetry of a bilinear form, with no sign on interchanging its arguments.

\begin{lem}\label{lem:reverse}
One has $\ell_\Lambda(a)=\ell_\Lambda(\tau(a))$. The form $H_\Lambda$ on $M(\Lambda)$ is symmetric and contravariant, and distinct dimension vectors are orthogonal.
\end{lem}
\begin{proof}
Order words with all raising modes first, then Cartans and finally lowering modes. Reversal by $\tau$ preserves length and the number of inverted pairs of types. For an ordered word the two coefficients vanish if either outer block is nonempty and agree on the commuting Cartan block otherwise.

Induct on length and then inversions. Interchanging an adjacent $fe$ uses the first relation of~\eqref{eq:mixed}, with one shorter term and one term having fewer inversions. The reversed word uses the same rule. For $\Psi_i e_j$ or $f_j\Psi_i$ expand $\varphi_{ij}(z-S)$ to move the Cartan across the root letter. The reversed exchange uses the same polynomial in shifts in each coefficient. At a fixed Cartan mode take the larger of the two bounds for the suffixes after these exchanges. This gives a single finite range of coefficients sufficient for both words. Comparing the resulting terms by induction proves the equality.

It follows that $H_\Lambda$ is symmetric, and orthogonality follows from the charge grading. For $a\in\widetilde Y$ and $u,v\in\Yp$ write $au\Omega=u'\Omega$ with $u'\in\Yp$. Then
\[
 H_\Lambda(u',v)=\ell_\Lambda(\tau(v)u')=\ell_\Lambda(\tau(v)au)
          =\ell_\Lambda(\tau(u)\tau(a)v).
\]
The last expression is $H_\Lambda(u,\tau(a)v\Omega)$ under the identification of $\Yp$ with $M(\Lambda)$.
\end{proof}

\subsection{Why a pointwise Laurent bound suffices}

The division used in Proposition~\ref{prop:verma} would fail for arbitrary sequences with a separate bound for each mode. For example $u_r(z)=z^r$ satisfies $(z-S)u=0$ although each entry is Laurent. For a vacuum coefficient we can move the Cartan current in the opposite direction to obtain a common bound.

\begin{lem}\label{lem:neutral}
In any restricted $\widetilde Y$-module with highest vector $\Omega$ of weight $\Lambda$, a word $w$ with at most as many raising as lowering letters satisfies $w\Omega=\ell_\Lambda(w)\Omega$. In particular the result is zero if $\chg(w)\ne0$.
\end{lem}
\begin{proof}
Induct lexicographically on the number of root letters, the number of Cartan letters and the number of pairs in which a lowering precedes a raising. If there are no Cartans, swap adjacent $fe$ as above. The resulting ordered word kills $\Omega$ unless it is empty.

Otherwise treat one Cartan mode as a coefficient of $T(z)=u\Psi_i(z)v\Omega$. Fix the suffix $v$ and vary the root indices of the prefix $u$ simultaneously. The sequence of vectors $T(z)$ has a common upper bound in $z$, since every prefix acts after the current on the same vector $v\Omega$. For each root slot $a$ in $u$ put $N_a=A_{i j_a}(z-S_a)$ and $D_a=D_{i j_a}(z-S_a)$. Write $E,F$ for the sets of raising and lowering slots of this prefix. Moving the current to the left by~\eqref{eq:mixed} gives
\[
 \left(\prod_{a\in E}N_a\prod_{a\in F}D_a\right)T(z)
 =
 \left(\prod_{a\in E}D_a\prod_{a\in F}N_a\right)\Psi_i(z)uv\Omega .
\]
By induction $uv\Omega=\ell_\Lambda(uv)\Omega$ for every choice of the prefix indices. The polynomial acting on the left has scalar leading coefficient $1$ or $-1$. It is invertible at infinity on Laurent series with coefficients in the vector space of all arrays of prefix indices. The solution is therefore the same as in $M(\Lambda)$, where total degree at most zero leaves only the vacuum component. Taking the required coefficient completes the induction.
\end{proof}

For homogeneous $u,v$ of equal charge, apply Lemma~\ref{lem:neutral} to $\tau(u)v$. When their charges differ, the degree-zero projection vanishes. Thus~\eqref{eq:shap} is independent of the choice of restricted graded realisation.
\section{The Shapovalov radical and the shuffle kernel}\label{sec:radical}

We first compare the scalar form with the shuffle map. We then construct the universal form by a Cartan projection on the quadratic mixed algebra. Throughout this section write $\JS=\ker\widetilde\Phi$ for the shuffle kernel in $\Yp$. We will identify $\JS$ with the face ideal only upon returning to the quivers of Table~\ref{tab:faces}.

\subsection{Lowering in shuffle coordinates}

Use spectral variables $t=-x$ for the Chern roots $x$ in~\eqref{eq:shuffle}. Thus a generator is the one-variable polynomial $t^r$. The signed kernel and its ratio are
\[
 k_{ij}(t,u)=(-1)^{[i>j]}\frac{A_{ij}(t-u)}{(t-u)^{[i=j]}},
 \qquad -\frac{k_{ij}(t,u)}{k_{ji}(u,t)}=\varphi_{ij}(t-u).
\]
For $i=j$ the ratio on the left is one. Let $X$ index the remaining variables $t_a$ of colours $i_a$. Write $F(x_i,X)$ for the polynomial obtained by assigning one additional spectral variable $x$ to colour $i$.

\begin{lem}\label{lem:remove}
If $w\in M(\Lambda)$ is homogeneous and $F=\widetilde\Phi(w)$ is taken in a dimension vector with positive $i$th component, then
\begin{equation}\label{eq:remove}
 \widetilde\Phi(f_{i,m}w)(X)
  =[x^{-1}]_\infty\, x^m \Lambda_i(x) F(x_i,X)
                 \prod_{a\in X}\frac{-1}{k_{i_a i}(t_a,x)} .
\end{equation}
When the colour is absent the lowering operator is zero. In particular $\JS$ is stable under all lowerings.
\end{lem}
\begin{proof}
It suffices to take a word. In the labelled expansion of its shuffle, group the assignments by the slot receiving $x$. If that slot is $b$, each earlier slot has the factor $k_{i_a i}(t_a,x)$, which cancels against its inverse and leaves $-1$. Each later slot contributes the ratio $\varphi_{i i_a}(x-t_a)$. The assignments of the remaining variables run exactly once through those of the shortened word. Since multiplication by $t_a$ on a labelled letter increments its index, the result is the shuffle of~\eqref{eq:delete}. This also handles repeated colours. All calculations may be made over the rational function field in the remaining variables before summing the assignments.
\end{proof}

\begin{prop}\label{prop:scalar}
For the loopless quivers of Section~\ref{sec:verma} and Laurent highest weights one has
\[
 \JS\subseteq\Rad H_\Lambda,\qquad
 \Rad H_\Lambda=\JS
 \quad\Longleftrightarrow\quad
 \Lambda_i(z)\notin K(z)\ \text{for all }i\in I.
\]
\end{prop}
\begin{proof}
A word of lowering modes sends an element of $\JS$ back into $\JS$ by Lemma~\ref{lem:remove}. The shuffle map is the identity on scalars, so $\JS$ has zero degree-zero component. This proves the inclusion.

Suppose all $\Lambda_i$ are nonrational. Take a homogeneous $w$ of positive degree with $F=\widetilde\Phi(w)\ne0$. Choose any colour $i$ occurring in its dimension vector. If all expressions in~\eqref{eq:remove} vanish for $m\ge0$, the series
\[
 \Lambda_i(x)F(x_i,X)\prod_{a\in X}\frac{-1}{k_{i_a i}(t_a,x)}
\]
has no negative powers of $x$. It has an upper bound in $x$, hence is a polynomial over $K(X)$. Multiplying by $\prod_{a\in X} A_{i_a i}(t_a-x)$ gives, up to a sign,
\begin{equation}\label{eq:moment}
 \Lambda_i(x) F(x_i,X)\prod_{\substack{a\in X\\ i_a=i}}(t_a-x).
\end{equation}
The factor multiplying $\Lambda_i(x)$ is a nonzero polynomial in $x,X$. Choose a monomial in $X$ whose coefficient in this factor is a nonzero $q(x)\in K[x]$. Since~\eqref{eq:moment} has no negative powers, $q(x)\Lambda_i(x)\in K[x]$. This contradicts nonrationality.

Thus some $f_{i,m}$ preserves nonvanishing of the shuffle image while reducing the total dimension by one. Repeating this step gives a lowering word with nonzero vacuum coefficient. It is the reversal of a raising word, so $w$ lies outside the radical. Orthogonality of distinct degrees extends the argument to arbitrary finite sums.

Conversely the degree-one matrix is
\begin{equation}\label{eq:degreeone}
 H_\Lambda(e_{i,m},e_{j,r})=[i=j]\,[z^{-m-r-1}]\Lambda_i(z).
\end{equation}
The positive sign comes from the odd anticommutator in~\eqref{eq:mixed}. Compare the commutator convention in~\cite[(4.6)]{P}. If $\Lambda_i$ is rational, choose $0\ne q(z)=\sum_{r=0}^d q_rz^r$ with $q(z)\Lambda_i(z)\in K[z]$. Then $\sum_r q_re_{i,r}$ pairs to zero with every one-letter word, hence with the whole module. Its shuffle image is $q(t)\ne0$.
\end{proof}

\subsection{Projection onto Cartan modes}\label{sec:hc}

We give an intrinsic description of the universal form. This Harish--Chandra projection must take account of changes in the highest Cartan exponent when a root letter moves past a current. For $L\in\mathbb N$ define the homogeneous left ideal and the vector subspace
\begin{align*}
 U_L&=\operatorname{span}_K\{u p_i[h]v:
   i\in I,\ h>L+\kappa_i(\chg v),\ u,v\text{ words in }\widetilde Y\},\\
 Z_L&=U_L+\sum_{i\in I,\ r\ge0}e_{i,r}\widetilde Y
            +\sum_{i\in I,\ r\ge0}\widetilde Y f_{i,r}.
\end{align*}
The empty word is allowed. In the next statement $\widetilde Y/Z_L$ is a quotient of vector spaces.

\begin{prop}\label{prop:hc}
For every $L$ the map
\[
 \mathcal B_L\longrightarrow\widetilde Y/Z_L,\qquad
 g\longmapsto [g((p_i[h])_{i\in I,\,h\le L})]
\]
is a linear isomorphism. The quotient maps followed by its inverses are compatible with the transitions of Section~\ref{sec:forms}. Their limit is a linear map $\HC:\widetilde Y\to\widehat{\mathcal B}$ with
\begin{equation}\label{eq:hc}
 H_{\rm univ}(u,v)=\HC(\tau(u)v).
\end{equation}
\end{prop}
\begin{proof}
First work in the left module $\widetilde Y/U_L$. On its charge $\gamma$ part every $p_i[h]$ with $h>L+\kappa_i(\gamma)$ acts by zero by the defining inequality. Order words on the class of one as in Lemma~\ref{lem:reverse}. When interchanging an adjacent $\Psi_i e_j$ or $f_j\Psi_i$, the suffix has fixed charge before the move and fixed charge after it. Both bounds are independent of the root index. Division by $D_{ij}(z-S)$ is therefore legitimate on the sequence of modes. In any fixed coefficient the bound on the exponent of the remaining Cartan letter leaves only finitely many terms of the expansion of $\varphi_{ij}(z-S)$. With the $fe$ exchange this gives a finite ordered expression by induction on length and inversions. Passing now to the vector space quotient by $Z_L$ discards both outer blocks whenever either is nonempty. In a pure Cartan word the suffix charge is zero, so only exponents at most $L$ remain. This gives surjectivity.

The formulas of Proposition~\ref{prop:verma} work over $\mathcal B_L$ for the weight $\mathbb B^{(L)}$ since the only leading coefficients inverted there are units of $K$. Every matrix coefficient of a fixed word on the vacuum is polynomial in finitely many $b_{i,h}$. The vacuum functional annihilates $U_L$ by the degree bound in that proposition. It kills the two outer spans by the grading and the highest-vector condition. It returns $g$ on the displayed class, proving injectivity. The induced projection is therefore precisely the universal vacuum functional at level $L$.

As $U_{L+1}\subset U_L$, passage from level $L+1$ to $L$ discards $p_i[L+1]$ in the pure Cartan block. This gives the stated compatibility and~\eqref{eq:hc}.
\end{proof}

\subsection{Universal and specialised radicals}

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
Symmetry follows from Lemma~\ref{lem:reverse}, also over $\mathcal B_L$. For the universal radical, Lemma~\ref{lem:remove} gives $\JS\subseteq\Rad H_{\rm univ}$ at every level. Conversely it suffices to use level zero with $b_{i,0}=1$. Write
\[
 R=K[b_{i,-m}:i\in I,\ m\ge1],
 \qquad \Lambda_i^{\rm gen}(z)=1+\sum_{m\ge1}b_{i,-m}z^{-m}.
\]
Over $\operatorname{Frac} R$ none of these series is rational. Indeed the coefficients of a putative nonzero polynomial denominator involve only finitely many parameters. Far enough along the series, a vanishing coefficient of its product with that denominator would give a nontrivial linear relation among new independent parameters. By Proposition~\ref{prop:scalar} the radical over this field is the scalar extension of $\JS$. The shuffle image over $R$ embeds into the image over $\operatorname{Frac} R$, since it is obtained by extending a $K$-vector space. Hence the radical on $\Yp\otimes_K R$ is exactly $\JS\otimes_K R$. Restricting to $\Yp$ proves the equality over $K$. The quotient assertion follows from the definition of the vertex-generated shuffle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shap}]
Return to Table~\ref{tab:faces} with the period assumption. Theorem~\ref{thm:kernel} identifies $\JS$ with $\JJ$ and with the kernel on each crystal. Proposition~\ref{prop:scalar} and Theorem~\ref{thm:universal} now give~\eqref{eq:allkernels}--\eqref{eq:irr}, using Theorem~\ref{thm:main} for the Hall identification. Symmetry was proved in Lemma~\ref{lem:reverse}.

For the weight $\Lambda^o$, the map
\[
 \pi_o:M(\Lambda^o)\longrightarrow V_o,\qquad
 u\Omega\longmapsto\widetilde\rho_o(u)\ket{\varnothing}
\]
is a surjective mixed module map by Proposition~\ref{prop:verma} and Theorems~\ref{thm:vac} and~\ref{thm:mixed}. Indeed~\eqref{eq:cartan} gives the common upper bound $\kappa_i(\mathbf d)$ in degree $\mathbf d$. The diagonal form from~\eqref{eq:gamma} has entries $\gamma_J\ne0$ and $\gamma_\varnothing=1$. It makes $e_{i,r}$ and $f_{i,r}$ adjoint and the Cartan modes self-adjoint. Thus $H_{\Lambda^o}$ is its pullback by $\pi_o$. Surjectivity and nondegeneracy give $\Rad H_{\Lambda^o}=\ker\pi_o$, which is the stated left ideal by~\eqref{eq:vac}.

For any $u\in\Yp$, the condition $u\Yp\subseteq L_o$ means that $u$ annihilates the entire positive orbit of the vacuum. Its span is $V_o$. Theorem~\ref{thm:kernel} now gives~\eqref{eq:core}. Finally $e_{j,0}$ for $j\ne o$ belongs to $L_o$ and has nonzero shuffle image, proving strictness.
\end{proof}

For a field specialisation $A\to k$ of a row of Table~\ref{tab:faces}, Theorem~\ref{thm:surface} and Proposition~\ref{prop:saturation} identify the Shapovalov quotient constructed over $k$ with the image of $Y_A^{\rm pres}\otimes_A k$ in the signed Hall fibre. No claim that the generic face relations generate the specialised kernel is needed. The torsion in Proposition~\ref{prop:torsion} illustrates why taking the image matters.

Two distinctions about specialisation of highest weights are useful. First, the intersection of the radicals for all weights of the form $1+\sum_{m=1}^{d_i}c_{i,m}z^{-m}$ at each vertex, with arbitrary finite $d_i$ and $c_{i,m}\in K$, is $\JS$. A nonzero generic matrix coefficient is a polynomial in finitely many parameters and has a nonzero specialisation over the infinite field $K$. In contrast, $e_{i,1}$ is in every crystal vacuum radical by~\eqref{eq:degreeone}. Even translating those weights does not suffice. For $a\in K$ set $\Lambda_i^{o,a}(z)=(1+C/(z-a))^{[i=o]}$. Since $\varphi_{ii}=1$, the recursion~\eqref{eq:recursive} gives
\[
 f_{i,m}e_{i,0}e_{i,1}\Omega
   =[i=o]C a^m(e_{i,1}-a e_{i,0})\Omega .
\]
All further lowerings kill this vector, and every other colour kills the original word. Hence $e_{i,0}e_{i,1}$ lies in every translated vacuum radical, although its signed shuffle is $-1$ in dimension $2\mathbf e_i$.

Second, if $o\to j$ is an arrow then $e_{j,0}\in L_o$ but $e_{j,0}e_{o,0}\notin L_o$. The one-arrow atom is addable after the trivial path and its coefficient is nonzero. Thus $L_o$ is not a right ideal. Quotienting by the two-sided ideal \emph{generated by} $L_o$ would leave just $K[\eta]/(\eta^2)$. Only $e_{o,0}$ survives, its square vanishes by~\eqref{eq:quadratic}, and sending it to $\eta$ and the other modes to zero respects every quadratic and face relation. The largest two-sided ideal \emph{contained in} $L_o$ instead recovers the positive Yangian.
\subsection{Comparison of bond signs}\label{sec:signs}

We return to Table~\ref{tab:faces} and spell out the convention in the comparison with~\cite{LY,GLY,L}. For $a_{ij}$ arrows from $i$ to $j$ our bond is
\[
 \varphi_{ij}(s)=(-1)^{a_{ji}}
     \frac{\prod_{\alpha:i\to j}(s+w_\alpha)}
          {\prod_{\alpha:j\to i}(s-w_\alpha)}.
\]
Since $a_{ij}a_{ji}=0$, the sign for the bond from $j$ to $i$ agrees with the starred convention of~\cite[(4.11)]{LY} and the rational specialisation of~\cite[(2.10)--(2.13)]{GLY}. In~\cite[(2.9)--(2.18)]{L} the statistics sign is $(-1)^{s_{ij}}$, the bond prefactor is $(-1)^{t_{ij}}$, and
\[
 2N_{ij}=s_{ij}+s_{ji}+t_{ij}+t_{ji}+a_{ij}+a_{ji}.
\]
Take zero Cartan shifts, $s_{ij}=1$ and $t_{ij}=a_{ji}$. Then $N_{ij}=1+a_{ij}+a_{ji}$ and $N_{ii}=1$.

In the field relations~\cite[(2.11)--(2.14)]{L}, keep the bond sign when clearing the denominator. For two raising or two lowering fields take negative powers in both variables. For a Cartan and a root field keep every Cartan exponent and negative root powers. Multiplication by the root variable then acts by the forward mode shift in~\eqref{eq:mixed}. For opposite roots of the same colour use the divided difference
\[
 -\frac{z^{-h-1}-w^{-h-1}}{z-w}
   =\sum_{r+m=h,\ r,m\ge0} z^{-r-1}w^{-m-1}\qquad (h\ge0).
\]
For $h<0$ the divided difference is polynomial. This gives the anticommutator in~\eqref{eq:mixed} coefficient by coefficient, even for bilateral Cartan fields. These prescriptions recover precisely our quadratic algebra.

There is also the choice $t'_{ij}=a_{ij}(a_{ij}-a_{ji})$ in~\cite[(2.19)]{L}. Its bond differs by $\delta_{ij}=(-1)^{a_{ij}+a_{ji}}$. To compare the reductions, introduce the bicharacter
\[
 b(\mathbf d,\mathbf h)=(-1)^{\sum_{i>j}(a_{ij}+a_{ji})d_i h_j}.
\]
In its arguments abbreviate $\mathbf e_i$ to $i$. For a positive word $u$ with ordered colours $i_1,\ldots,i_n$ let $B(u)=\prod_{p<q}b(i_p,i_q)$. Define $D_b(u)=B(u)u$ on the free positive word space and extend linearly.

\begin{prop}\label{prop:phase}
For the second choice of bond, the positive relations are transported by $D_b$. More precisely, replacing each term in each face relation by its image under $D_b$ presents the $b$-twist of $Y_{\rm face}^+$, with product $u\cdot_b v=b(\deg u,\deg v)uv$ on homogeneous elements. The crystal kernel and the universal radical are carried to their counterparts under the same map, using the graded actions below.
\end{prop}
\begin{proof}
The ratio $b(i,j)/b(j,i)$ equals $\delta_{ij}$. Thus $D_b$ takes the quadratic exchanges to the new ones up to common signs. Since $B(uv)=B(u)B(v)b(\deg u,\deg v)$, it also transports the ideal generated by the relations. Thus $D_b$ induces the indicated change of presentation on the quadratic and reduced positive quotients.

On a vector $v$ of charge $\mathbf d$ in a graded module, set
\[
 \begin{aligned}
 e'_{i,r}v&=b(i,\mathbf d)e_{i,r}v,&
 f'_{i,r}v&=b(\mathbf d,i)f_{i,r}v,\\
 \Psi'_i(z)v&=b(i,\mathbf d)b(\mathbf d,i)\Psi_i(z)v .
 \end{aligned}
\]
In an exchange of two raising modes, two lowering modes or a Cartan current with a root mode, the ratio of the new multipliers is $\delta_{ij}$. In the products $e_{i,r} f_{j,m}$ and $f_{j,m}e_{i,r}$ the common factor is $b(i,\mathbf d)b(\mathbf d,j)b(i,j)$, exactly the Cartan multiplier when $i=j$. A positive word $u$ contributes the factor $B(u)b(\deg u,\mathbf d)$, so the kernel on all states transforms by $D_b$. Reversing the order of the pairs changes $B(u)$ by the factor $b(\deg u,\deg u)$, independent of the order. The reversed relations therefore transform as required. Applying the change twice recovers the original action.

The change preserves Laurent bounds and the weight of a highest vector in degree zero. For words $u,v$ of degree $\mathbf d$, the form in the changed module satisfies
\[
 H'_\Lambda(u,v)=b(\mathbf d,\mathbf d)B(u)B(v)H_\Lambda(u,v).
\]
Indeed $\tau(u)$ removes letters in the order $i_1,\ldots,i_n$ from total charge $\mathbf d$, so its multiplier is $\prod_{p<q}b(i_q,i_p)=b(\mathbf d,\mathbf d)B(u)$. Different degrees are orthogonal. This proves the assertion for scalar forms and for every level of the universal form.
\end{proof}

The comparison specifies the positive halves and the change of graded actions. It does not identify the annihilator of the full mixed action with the ideal generated by the positive and negative face relations.
\section{What fails for bilateral Cartan actions}\label{sec:bilateral}

We prove Theorem~\ref{thm:bilateral} by constructing two different vacuum functionals at one and the same rational highest weight. The restricted one annihilates the face coefficients by Theorem~\ref{thm:shap}. In the other representation, a bilateral series killed by a linear polynomial allows a chain of additions to close around a face.

\subsection{A cycle in each model}

For each row of Table~\ref{tab:faces} we use the face and successive vertices shown below.
\[
\begin{array}{c|ccccc}
 &\mathbb P^2&\mathbb F_0&\mathbb F_1&\mathrm{dP}_2&\mathrm{dP}_3\\ \hline
 F&aei&acfh&bei&khj&gik\\
 (j_1,\ldots,j_n)&(1,2,3)&(1,2,3,4)&(1,3,4)&(2,4,5)&(1,3,5)
\end{array}
\]
In this section $n$ is the length of the chosen face. Write $\alpha_s:j_s\to j_{s+1}$ for the chosen arrow at step $s$, with $j_{n+1}=j_1$. Thus we index these arrows by their tails. Each induced subquiver consists of the cycle and possibly arrows parallel to its edges. Put
\[
 t_1=1,\qquad t_{s+1}=t_s+w_{\alpha_s}\quad(1\le s\le n).
\]
Then $t_{n+1}=t_1$. Every $t_s$ and each $t_n+w_\beta$ for $\beta:j_n\to j_1$ is nonzero in $K$, since its degree-zero part in $A$ is one.

Parallel arrows on the chosen cycles have distinct weights. Here is a direct check. The difference of two parallel edges is an integral cycle in $\Sigma$. To show it has nonzero homology class it suffices to exhibit a cellular cocycle with different values on the two edges. For the first three rows the following lists, in the arrow order of Table~\ref{tab:faces}, sum to zero on every face and separate the relevant parallel arrows.
\[
 \begin{array}{c|l}
 \mathbb P^2&(1,0,-1,1,0,-1,1,0,-1)\\
 \mathbb F_0&(1,0,-1,0,1,0,-1,0)\\
 \mathbb F_1&(1,0,0,1,-1,-2,0,0,1,0).
 \end{array}
\]
These auxiliary cocycles only test the homology classes. Injectivity of the period map in Section~\ref{sec:weights} gives the assertion for the actual weights. The last two induced cycles have no parallel arrows.

\subsection{The representation and the face coefficient}

\begin{proof}[Proof of Theorem~\ref{thm:bilateral}]
Let $V$ have basis $v_0,\ldots,v_n$, where $\deg v_p=\sum_{s=1}^p\mathbf e_{j_s}$, and take $\Omega=v_0$. Write $E_{ab}v_c=[b=c]v_a$ for the matrix units. Set
\[
 e_{j_s,r}=t_s^r E_{s,s-1},\qquad
 f_{j_s,r}=t_s^r E_{s-1,s}\qquad(1\le s\le n,\ r\ge0),
\]
with zero root operators at the remaining vertices. Define the diagonal entries $b_{i,p}(z)$ by $\Psi_i(z)v_p=b_{i,p}(z)v_p$. For $2\le s\le n$ use the bilateral series
\[
 \delta_{t_s}(z)=\sum_{h\in\mathbb Z}t_s^h z^{-h-1},
 \qquad b_{j_s,p}(z)=[p\in\{s-1,s\}]\delta_{t_s}(z).
\]
Multiplication by $z-t_s$ kills this nonzero series. The entries at inactive vertices are zero. Write $[\,\cdot\,]_0$ for Taylor expansion at zero. For the first vertex expand $B_*(z)=(z-t_1)^{-1}$ at infinity and set
\[
 G(z)=A_{j_1j_2}(z-t_2)B_*(z),\qquad
 b_{j_1,p}(z)=
 \begin{cases}
 B_*(z)&p=0,1,\\
 G(z)&2\le p<n,\\
 \displaystyle\left[\frac{G(z)}{A_{j_n j_1}(t_n-z)}\right]_0&p=n.
 \end{cases}
\]
The chosen first arrow gives the factor $z-t_1$, so $G$ is polynomial. All denominator factors at zero in the last entry are nonzero. Consequently that entry has no negative powers. The highest weight $\Lambda_i(z)=b_{i,0}(z)$ is rational and expanded at infinity, but the action on $V$ is not restricted.

Only two consecutive steps can give a nonzero product of two raising operators. For the steps $s,s+1$, the factor $A_{j_s j_{s+1}}(t_s-t_{s+1})$ vanishes, as required by~\eqref{eq:quadratic}. Transposition gives the reversed relations. Different colours have zero mixed anticommutators. At $j_s$ the anticommutator at modes $r,m$ is
\[
 t_s^{r+m}(E_{s-1,s-1}+E_{s,s}),
\]
which equals the coefficient of $z^{-r-m-1}$ in $\Psi_{j_s}(z)$, including for $s=1$. The Cartan coefficients commute. Both remaining exchanges of~\eqref{eq:mixed} amount to
\begin{equation}\label{eq:edgecheck}
 A_{j_s i}(t_s-z)b_{i,s}(z)
   =A_{i j_s}(z-t_s)b_{i,s-1}(z).
\end{equation}
For $i=j_1$ the two changes at steps $2,n$ are precisely the defining identities for $G$ and the Taylor series. For $i=j_a$ with $a\ge2$ the entry is unchanged on its own step. At the preceding step the factor $t_a-z$ kills the new entry, and at the following step, if present, the factor $z-t_a$ kills the old one. All other identities follow from the absence of chords or from zero entries. This proves the mixed relations.

The mode-zero operators generate all matrix units, so $V$ is simple. Its basis is orthonormal for a symmetric contravariant bilinear form because the root modes are opposite transposes and the Cartans are diagonal. If nonzero vacuum eigenvalues are desired at every vertex, one may add to each $b_{i,p}$ with $b_{i,0}=0$ the polynomial
\[
 \prod_{s\le p}A_{i j_s}(z-t_s)
 \prod_{s>p} A_{j_s i}(t_s-z),
\]
where $1\le s\le n$. These additional entries satisfy~\eqref{eq:edgecheck} separately and do not affect the negative powers of the currents.

Finally take $R=[\prod_{s=1}^n z_{j_s}^{-1}]\mathcal E_F(z)$ in $\Yp$. Only the descending order $j_n,\ldots,j_1$ can act nontrivially on $v_0$. Each decoration evaluates by shifting the corresponding mode, hence by substituting $z_{j_s}=t_s$. Arrows parallel to the closing edge point forward in this order and do not contribute. We obtain
\[
 Rv_0=\pm c_F v_n,\qquad
 c_F=\prod_{s=1}^{n-1}
  \prod_{\substack{\beta:j_s\to j_{s+1}\\\beta\ne\alpha_s}}
        (w_\beta-w_{\alpha_s})\ne0 .
\]
It follows that $[\Omega]\tau(R)R\Omega=c_F^2$. In particular this value is one on the triangle $gik$ of $\mathrm{dP}_3$. The restricted value at the same weight is zero by~\eqref{eq:irr}.
\end{proof}

These examples also explain the role of $U_L$ in Proposition~\ref{prop:hc}. Without the cutoff, $\tau(R)R$ cannot be represented by a polynomial in the Cartan modes modulo the two outer spans $\sum_{i,r}e_{i,r}\widetilde Y+\sum_{i,r}\widetilde Y f_{i,r}$. Both vacuum functionals vanish on those spans and agree on every Cartan polynomial, yet they take different values on this element.
\clearpage
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\phantomsection
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright
\bibitem{B} R. Bocklandt.
\emph{Consistency conditions for dimer models}.
\href{https://doi.org/10.1017/S0017089512000080}{Glasgow Math. J. \textbf{54} (2012), 429--447}.
Numbering follows~\href{https://arxiv.org/abs/1104.1592v1}{arXiv:1104.1592v1}.

\bibitem{D} B. Davison.
\emph{Consistency conditions for brane tilings}.
\href{https://doi.org/10.1016/j.jalgebra.2011.05.005}{J. Algebra \textbf{338} (2011), 1--23}.
Numbering follows~\href{https://arxiv.org/abs/0812.4185v4}{arXiv:0812.4185v4}.

\bibitem{DM} B. Davison and S. Meinhardt.
\emph{Cohomological Donaldson--Thomas theory of a quiver with potential and quantum enveloping algebras}.
\href{https://doi.org/10.1007/s00222-020-00961-y}{Invent. Math. \textbf{221} (2020), 777--871}.
Numbering follows~\href{https://arxiv.org/abs/1601.02479v5}{arXiv:1601.02479v5}.

\bibitem{GLY} D. Galakhov, W. Li and M. Yamazaki.
\emph{Toroidal and elliptic quiver BPS algebras and beyond}.
\href{https://doi.org/10.1007/JHEP02(2022)024}{J. High Energy Phys. 02 (2022), 024}.
Numbering follows~\href{https://arxiv.org/abs/2108.10286v2}{arXiv:2108.10286v2}.

\bibitem{L} W. Li.
\emph{Quiver algebras and their representations for arbitrary quivers}.
\href{https://doi.org/10.1007/JHEP12(2024)089}{J. High Energy Phys. 12 (2024), 089}.
Numbering follows~\href{https://arxiv.org/abs/2303.05521v3}{arXiv:2303.05521v3}.

\bibitem{LY} W. Li and M. Yamazaki.
\emph{Quiver Yangian from crystal melting}.
\href{https://doi.org/10.1007/JHEP11(2020)035}{J. High Energy Phys. 11 (2020), 035}.
Numbering and sign conventions follow~\href{https://arxiv.org/abs/2003.08909v3}{arXiv:2003.08909v3}.

\bibitem{N} A. Negu\c{t}.
\emph{Reduced quiver quantum toroidal algebras}.
\href{https://doi.org/10.1017/S1474748024000306}{J. Inst. Math. Jussieu \textbf{24} (2025), 341--369}.
Assumptions and numbering follow~\href{https://arxiv.org/abs/2301.00703v5}{arXiv:2301.00703v5}.

\bibitem{P} T. Proch\'azka.
\emph{$\mathcal W$-symmetry, topological vertex and affine Yangian}.
\href{https://doi.org/10.1007/JHEP10(2016)077}{J. High Energy Phys. 10 (2016), 077}.
Numbering follows~\href{https://arxiv.org/abs/1512.07178v2}{arXiv:1512.07178v2}.

\bibitem{X} Y. Xing.
\emph{Equivariant shuffles and defining relations for critical cohomological Hall algebras in quiver models of local del Pezzo surfaces}.
\href{https://hexagonmath.org/2612.08095v1}{Hexagon 2612.08095v1} (2026).
\end{thebibliography}
\end{document}